\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathrsfs}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,citecolor=red,linkcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\Supp}{\operatorname{Supp}}

\newcommand{\num}{\operatorname{num}}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}

\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Sha}{\operatorname{Sha}}

\newcommand{\Gal}{\operatorname{Gal}}

\def\bg{\bigg}
\def\({\bg(}
\def\){\bg)}
\def\t{\text}

\def\mo{{\rm{mod}\ }}
\def\pmod#1{\ (\mo\ #1)}

\def\lcm{\rm{lcm}}

\def\Ack{\medskip\noindent {\bf Acknowledgments}}

\begin{document}
\hbox{Preprint}
\medskip

\title[$\mathbb Z$ is diophantine over $\mathbb Q$
with 19 unknowns]{$\mathbb Z$ is diophantine over $\mathbb Q$ with 19 unknowns}

\author[Zhi-Wei Sun]{Zhi-Wei Sun}
\address{School of Mathematics, Nanjing University, Nanjing 210093, People's Republic of China}
\email{zwsun@nju.edu.cn}

\author[Yutian Li]{Yutian Li}
\address{School of Mathematics and Statistics, Nanfang College, Guangzhou 510970, Guangdong, People's Republic of China}
\email{yutianlee@gmail.com}


\begin{abstract}
 Recently, OpenAI proved that Hilbert's Tenth Problem over the field $\mathbb
Q$ of rational numbers has a negative solution. Soon after this, $\mathbb Z$
was proved to be diophantine over $\mathbb Q$, i.e., 
there is an integer-coefficient polynomial $F(x,y_1,\ldots,y_n)$ such that for
any $x\in\mathbb Q$ we have $$ x\in\mathbb Z\quad\iff
\exists\,y_1,\ldots,y_{n}\in\mathbb Q\ [F(x,y_1,\ldots,y_{n})=0].$$ 
In this paper, we
prove the existence of such a polynomial $F$ with $n=19$. 
\end{abstract}
\maketitle
\enlargethispage{2pt}

\section{Introduction}\label{sec:intro}

Hilbert's Tenth Problem over a ring asks for an algorithm deciding whether an arbitrary polynomial over the ring has a zero in that ring.  The negative solution over $\Z$ was completed by Matiyasevich \cite{Mat} in 1970 following Davis, Putnam and Robinson \cite{DPR}.
Recently, Sun \cite{Sun9} proved further that there is no algorithm to decide for any integer-coefficient polynomial equations with 9 unknowns whether it has integer solutions.

Let $\Q$ be the field of rational numbers. Robinson \cite{Rob} found a first-order definition of $\Z$ in $\Q$, Poonen \cite{Poonen} refined such definitions, and Koenigsmann \cite{Koen} gave an existential definition of $\Q\setminus\Z$. A subset $A$ of $\Q$ is \emph{diophantine over $\mathbb Q$ with $n$ unknowns} if there is a polynomial
$F\in\mathbb Z[X,Y_1,\ldots,Y_n]$ such that for every $x\in\Q$ we have
\begin{equation}\label{eq:def}
 x\in A\quad\Longleftrightarrow\quad
 \exists (y_1,\ldots,y_n)\in\Q^n\ [F(x,y_1,\ldots,y_n)=0].
\end{equation}
 Daans \cite{Daans} showed that $\Q\setminus\Z$ is Diophantine with $10$ unknowns, and Sun \cite{Sun7} reduced this number to $7$.

In 2026, the OpenAI preprint \cite{OAI} presents a negative solution of Hilbert's Tenth Problem over $\Q$. Its approach combines elliptic curves, $p$-adic formal groups, Diophantine geometry, Selmer groups, height theory and model-theoretic compactness. 
Motivated by this work, Sun \cite{Sun38} proved further that there is no algorithm to decide for any polynomial equation with integer coefficients and 38 unknowns whether it has solutions over $\Q$,
and \cite{Glazer,BB} proved that $\Z$ is diophantine over $\Q$.

The purpose of the present paper is to obtain a $19$-unknown diophantine definition of $\Z$ over $\Q$. 
Namely, we establish the following result. 

\begin{theorem}\label{thm:main}
$\Z$ is diophantine over $\Q$ with $19$ unknowns, i.e., there is a polynomial
\[
 F_{19}\in\Z[X,Y_1,\ldots,Y_{19}]
\]
such that for every $x\in\Q$ we have
\[
 x\in\Z\quad\Longleftrightarrow\quad
 \exists y\in\Q^{19}\ [F_{19}(x,y)=0].
\]
\end{theorem}

We adapt the shared-carrier method of \cite[Sections 4--6 and 10--15]{Sun38} using disjoint contact configurations and rational gate functions. A single coefficient-five genus-one covering simultaneously carries the scalar source and two ordinary height-contact sources. A finite Selmer calculation produces the required Kummer class, while the square-denominator criterion of Bhargava and Burungale \cite{BB} replaces the three separate pole predicates by one terminal equation.

We write $h$ for the absolute logarithmic Weil height, $H(x)=\exp(h(x))$ for a rational number $x$, and $\num(x)$ for its signed numerator in lowest terms. For a prime $p$, normalize $v_p(p)=1$ and $v_p(0)=+\infty$; valuations at places above $p$ are normalized to restrict to $v_p$. The squareclass of a nonzero rational $x$ is denoted by $[x]$ in $\Q^\times/\Q^{\times2}$, and $[x]_p$ denotes its local class. For a rational number or a finite list of rational numbers, $\Supp$ denotes the set of prime divisors of the nonzero numerators and denominators. The notation $[m]P$ denotes multiplication of an elliptic-curve point by an integer $m$. We use $O$ for the identity point.

\section{The carrier and the certificate}\label{sec:carrier}

Put
\[
 K=\Q(\sqrt2)\ \ \t{and}\ \ a=3-\sqrt2,
\]
and consider the elliptic cure
\begin{equation}\label{eq:curve}
 E:\,y^2=x^3-a^2x
\end{equation}
over $K$. 
Let $\sigma$ denote the nontrivial automorphism of $K/\Q$. For $\lambda_0=3-2\sqrt2$, clearly $(3-\sqrt2)\lambda_0^2=75-53\sqrt2$, and
\[
 \tau:(x,y)\longmapsto(\lambda_0^2x,\lambda_0^3y)
\]
is an isomorphism from $E$ to the carrier curve of \cite[Section 3.1]{Sun38}. The element $\lambda_0$ is a unit of norm one. The cyclic-subgroup calculation there gives a fixed even integer $m>0$ and a nontorsion generator of the image of multiplication by $m$ on that curve. Transport the generator by $\tau^{-1}$ and call it $P$. Thus
\begin{equation}\label{eq:cyclic}
 [m]E(K)=\Z P.
\end{equation}
In particular $P\in 2E(K)$. Since $\lambda_0$ is a unit, the reduction-cardinality statements for the carrier of \cite[Section 7]{Sun38} apply to $E$ at the same good primes. Represent the seven points
\begin{equation}\label{eq:ninepoints}
 Q,N,T,H,U_1,U_2,U_3\in[m]E(K)
\end{equation}
(which will be chosen later)
by the two rational components of the abscissa of an affine preimage under $[m]$; their ordinates are finite algebraic choices. Fix a positive integer $M$, to be chosen sufficiently large at the end of the soundness argument. Put
\begin{equation}\label{eq:roots}
 Z=[M]Q,\qquad (P_1,P_2,P_3)=(N,T,Z),
 \qquad (P_1,P_2,P_3)=([n]P,[t]P,[z]P).
\end{equation}
Require $Q,N,T,Z,H,V_0\ne O$ with $V_0$ defined later, and also require $N\notin\{P,[2401]P\}$. In particular,
\begin{equation}\label{eq:cdef}
 z\in M\Z\setminus\{0\}\ \ \t{and}\ \ n\notin\{0,1,2401\}.
\end{equation}
The point $Z$ is computed from $Q$, not represented by additional free coordinates. Every nonzero point of $\Z P$ has nonzero abscissa and ordinate. All guards and group operations use the finite charts in Section~\ref{sec:compile}.

Define the fixed integer polynomials
\begin{align*}
 r_*(Y)&=Y(Y-1)(Y-2401)(32Y+343)(2Y-1),\\
 a_{\rm P}(Y)&=1+r_*(Y)^2\ \ \t{and}\ \ 
 \mathfrak D(Y)=a_{\rm P}(Y)^2-1.
\end{align*}
The guards on $N$ imply $r_*(n)\ne0$: the only integral roots of $r_*$ are $0,1,2401$. Thus $a_{\rm P}(n)\ge2$, and $\mathfrak D(n)>0$ is a nonsquare integer. The new source discrepancy is the fixed integer polynomial
\begin{equation}\label{eq:Delta}
 \Delta(n,t,z)=(t-nz+1)^2-\mathfrak D(n)z^2-1.
\end{equation}
Its total degree is at most $22$. The desired source relations are $\Delta(n,t,z)=0$ and $n=\beta$, where for the input $X\in\Q$ we put
\begin{equation}\label{eq:beta-r0}
 \beta=2X^2+3\ \ \t{and}\ \ r_0=r_*(\beta).
\end{equation}
The scalar $r_0$ is nonzero: $\beta\ge3$ and $\beta=2401$ would require $X^2=1199$, which is not a rational square. We later put
\begin{equation}\label{eq:rdef}
 r=\mu\Gamma_0^2r_0,
\end{equation}
where $\mu$ belongs to a fixed finite signed multiplier list, and $\Gamma_0$ is a fixed positive integer. For integer inputs the completeness branch is chosen with $r>0$.

\subsection{The fixed local test lists}\label{subsec:lists}

Use the anchor $64$, and set
\begin{equation}\label{eq:Vi}
 V_0=H-[64]P\ \ \t{and}\ \  V_i=U_i-[64]P_i\quad(1\le i\le3).
\end{equation}
For an affine point $V$ in $\Z P$, put $z_E(V)=-x(V)/y(V)$ and $\rho_E(V)=1/x(V)$, setting both functions to zero at $O$; on the conjugate curve use the same formulas with conjugated coefficients. Put $k_L=24\cdot22=528$ and $k_N=16$. The formal logarithm and its truncation are
\[
 \ell(Z)=\sum_{j\ge0}(-1)^j\binom{2j}{j}\frac{a^{2j}}{4j+1}Z^{4j+1}
 \] and
 \[\ell_{k_L}(Z)=\sum_{4j+1\le k_L}(-1)^j\binom{2j}{j}\frac{a^{2j}}{4j+1}Z^{4j+1}.
\]
These follow by integrating the invariant differential $(1+4a^2Z^4)^{-1/2}\,dZ$. The conjugate truncation is $\ell_{k_L}^\sigma$. Require both denominators in the following formulas to be nonzero, and define
\begin{equation}\label{eq:Li}
 L_i=\frac{\ell_{k_L}(z_E(U_i))}{\ell_{k_L}(z_E(H))}\ \ \t{and}\ \ 
 L_i'=\frac{\ell_{k_L}^\sigma(z_E(V_i^{\sigma}))}{\ell_{k_L}^\sigma(z_E(V_0^{\sigma}))}.
\end{equation}
The ordinary tests are divided into a Pell list $L$ (roles $1,2,3$) and an input list $N$ (role $1$):
\begin{center}
\begin{tabular}{llcc}
\toprule
List&Functions&Number&Tag\\
\midrule
$L$&$\rho_E(H),\rho_E(V_0^\sigma),\rho_E(U_i),\rho_E(V_i^\sigma)$ ($i=1,2,3$)&8&1\\
$L$&$L_i-L_i'$ ($i=1,2,3$)&3&$k_L$\\
$L$&$\Delta(L_1,L_2,L_3)$&1&$k_L$\\
$N$&$\rho_E(H),\rho_E(V_0^\sigma),\rho_E(U_1),\rho_E(V_1^\sigma)$&4&1\\
$N$&$L_1-L_1'$&1&$k_L$\\
$N$&$L_1-\beta$&1&$k_N$\\
\bottomrule
\end{tabular}
\end{center}
The repeated anchor and first-role tests are entries of the two lists, not additional coordinates. Each occurrence of a test $D$ with tag $k$ is labelled by its group $G\in\{L,N\}$. There are only three local points even though the first role occurs in both lists.

The ten rational scalar tests $G_i$ are the rational components in the basis $1,\sqrt2$ of the five functions
\begin{equation}\label{eq:scalarfunctions}
 \rho_E(H),\quad \rho_E(Z),\quad \rho_E(T),\quad
 \frac{z_E(Z)}{z_E(H)},\quad \frac{z_E(T)}{z_E(Z)}-\beta .
\end{equation}
Their respective tags (for each of the two components) are $1,1,1,48,1$. The nonidentity guards make the denominators nonzero. The last pair is a new scalar test: it will transfer the contacts of $\beta$ to the Pell discriminant after $\Delta=0$ has been proved.

We use the formal-comparison input of \cite[Lemma 3.2]{Sun38} at precision $k_L$. Its validity at this precision follows from the general truncation statement there. Indeed, the formal logarithm coefficients satisfy $v_{\mathfrak p}(c_j)\ge-v_p(j)$ at good unramified primes, and for $p>k_L+1$ and $v_{\mathfrak p}(Z)\ge1$ the omitted terms have valuation at least $v_{\mathfrak p}(Z)+k_L$. On the formal subgroup the logarithm preserves the valuation and is additive. Consequently its quotient for two multiples of $P$ is their index quotient, the truncated quotient has the same valuation, and when the index quotient is integral the two quotients agree to precision $k_L$. The same statements hold for the conjugate curve. All the exceptional primes, including those at most $k_L+1$, are included in the fixed core.

\begin{lemma}\label{lem:local-comparison23}
Let $p$ be outside the fixed exceptional set. If all ten scalar tests have their required valuations, then $p^{48}\mid z$. If additionally $\beta$ is integral at $p$, then $t/z$ is integral at $p$ and $t/z\equiv\beta\pmod p$. If the Pell list has its required valuations at one place over $p$, or the input list has them, respectively, then
\begin{equation}\label{eq:ordinary-local}
 p^{k_L}\mid\Delta(n,t,z)\quad(\Delta(n,t,z)\ne0),\qquad
 p^{k_N}\mid\num(\beta-n)\quad(\beta\ne n),
\end{equation}
respectively.
\end{lemma}
\begin{proof}
Write $H=[h_0]P$. The first six scalar inequalities put $H,Z,T$ into the formal groups at all places over $p$. The componentwise conditions for the fourth function and the formal valuation identity give $v_p(z)-v_p(h_0)\ge48$, so $p^{48}\mid z$. If $\beta$ is integral at $p$, the fifth function gives the integrality of the quotient of the formal parameters of $T$ and $Z$, and thus of $t/z$. In a good unramified formal group the parameter and its logarithm agree modulo the next valuation depth. For an integral quotient of two such parameters this gives
\[
 \frac{t}{z}=\frac{\ell(z_E(T))}{\ell(z_E(Z))}
 \equiv\frac{z_E(T)}{z_E(Z)}\equiv\beta\pmod{\mathfrak p}.
\]
The two rational quantities therefore agree modulo $p$. A scalar inequality imposed at any one place is an inequality on a rational component and hence holds in $\Q_p$.

For either ordinary list, use just its roles and write $P_i=[n_i]P$, $U_i=[m_i]P$. At the chosen place the formal-group tests put the points in the two formal groups (one conjugated). The index quotients are $m_i/h_0$ and $(m_i-64n_i)/(h_0-64)$. At least one denominator is a $p$-unit, since $p\nmid64$. Its truncated quotient is integral, and $v_{\mathfrak p}(L_i-L_i')\ge k_L$ makes the other integral. The valuation identity makes both index quotients integral. The precision-$k_L$ comparison gives
\[
 64L_i\equiv h_0L_i-(h_0-64)L_i'\equiv64n_i\pmod{\mathfrak p^{k_L}}.
\]
So $L_i\equiv n_i\pmod{\mathfrak p^{k_L}}$. A zero numerator is interpreted as zero, including the identity chart. Substitution in the fixed integer polynomial $\Delta$ proves the Pell assertion. The final input test gives $v_p(\beta-n)\ge k_N$; if the difference is nonzero, its reduced denominator is a unit at $p$. This proves the input assertion.
\end{proof}

For the height input, the five contacts of the scalar argument are
\[
 \mathscr C=\{\infty,\,0,\,1,\,2401,\,-343/32\}.
\]
For a fixed finite contact set $\mathscr D$ in $\mathbb P^1(\Q)$ and a fixed exceptional prime set $S'$, let $M_{\mathscr D,S'}(a)$ be the product of the primes $p\notin S'$ at which the normalized depth at one of the contacts is positive and odd. For a homogeneous coordinate pair $(u:v)$ this depth is $v_p(L(u,v))-\min(v_p(u),v_p(v))$, where $L$ is a primitive integral linear form for the contact. For the infinite contact take $L(u,v)=v$. We record the required height bound, explicitly assumed in Theorem~\ref{thm:main}, and the reduction of this bound to the cited arithmetic geometry using the method of \cite[Section 3]{BB}, with a different quaternionic discriminant. The five-contact configuration used in the first version of \cite{BB} 
is recovered from the classical explicit quotient equations.

\begin{lemma}\label{lem:fivecontact}
There is a fixed finite set $S_{\rm geom}$ of primes such that, for $\mathscr D=\mathscr C$ or any fixed rational projective transform of $\mathscr C$, and any fixed finite set $S'$ containing $S_{\rm geom}$ and the coefficient and determinant primes of that transform, one has
\begin{equation}\label{eq:height-input23}
 h(a)\le C_{\mathscr D,S'}M_{\mathscr D,S'}(a)^{24}\quad (a\notin\mathscr D)
\end{equation}
with a constant independent of $a\in\mathbb P^1(\Q)$.
\end{lemma}
\begin{proof}[Reduction to the cited height and geometric inputs]
Let $B$ be the indefinite rational quaternion algebra of discriminant $210$, let $\mathcal O$ be a maximal order, and let $V$ be the corresponding level-one Shimura curve over $\Q$. Its Atkin--Lehner group is $W=\{w_m:m\mid210\}\cong(\Z/2\Z)^4$. The standard genus formula gives $g(V)=5$: both elliptic-point terms vanish, since $5$ splits in $\Q(\sqrt{-1})$ and $7$ splits in $\Q(\sqrt{-3})$ (see \cite{Rot02,Voight}). By \cite[Theorem 4.2, Table 2]{GR06} and \cite[Table III]{Rot02}, the five quotients $V/\langle w_m\rangle$ for $m=30,42,70,105,210$ have genus one. Each such involution has eight fixed points by Riemann--Hurwitz. A point stabilizer for $W$ is cyclic, by its faithful tangent action, so a nontrivial stabilizer has order two. Thus each of the five involutions gives one distinct branch value of $V\to V/W$. If the total number of branch values is $r$ and the quotient genus is $g_*$, Riemann--Hurwitz gives $8=16(2g_*-2)+8r$. Since $r\ge5$, necessarily $g_*=0$ and $r=5$. Each branch value $P_m$ is rational, since it is uniquely specified by its rational inertia involution. In particular $V/W\cong\mathbb P^1_\Q$.

We compute its five labelled branch values. Over $\overline\Q$, the group $W/\langle w_m\rangle$ acts faithfully on the genus-one curve $V/\langle w_m\rangle$. After choosing an origin, its translation subgroup is the full group of two-torsion translations: it has order four because the linear image has order at most two, and an exponent-two translation subgroup has order at most four. Quotienting first by these translations gives a genus-one curve with the same $j$-invariant, by multiplication by two. The remaining double cover of $V/W$ is branched precisely at the four $P_n$ with $n\ne m$. Indeed, at $P_m$ the first genus-one quotient is unramified over $V/W$; at the other four values the induced inertia has fixed points on the genus-one curve and is therefore not a nontrivial translation.

Write $J(\lambda)=256(1-\lambda+\lambda^2)^3/(\lambda^2(1-\lambda)^2)$ for the Legendre $j$-invariant. The quotient models in \cite[Table 2]{GR06} and \cite[Table III]{Rot02} give the following data (only the $j$-invariants of the genus-one curves are used):
\[
\begin{array}{c|rrrrr}
 m&30&42&70&105&210\\ \hline
 \lambda&-2400&32/375&225&-1024/5&-3/32
\end{array}
\]
Here $j(V/\langle w_m\rangle)=J(\lambda)$ in each column. For example, for a binary quartic with coefficients $(a_4,a_3,a_2,a_1,a_0)$ these equalities follow by substituting into
\[
\begin{gathered}
 I=12a_4a_0-3a_3a_1+a_2^2,\\
 J_0=72a_4a_2a_0+9a_3a_2a_1-27a_4a_1^2-27a_3^2a_0-2a_2^3,
\\ j=\frac{6912I^3}{4I^3-J_0^2}.
\end{gathered}
\]
For $m=210$ the model is $y^2+xy=x^3+x^2-23x+33$.
Normalize a rational coordinate $z$ by $z(P_{42})=\infty$, $z(P_{105})=0$, $z(P_{30})=1$. Write $A_*=z(P_{70})$ and $B_*=z(P_{210})$. Omitting one branch value at a time gives
\[
\begin{aligned}
 J(A_*)&=J(-3/32),& J(B_*)&=J(225),\\
 J(B_*/A_*)&=J(-2400),&
 J((B_*-1)/(A_*-1))&=J(-1024/5).
\end{aligned}
\]
The fibre of $J$ at each of these nonspecial values is the six-element set
$\{\lambda,1/\lambda,1-\lambda,1/(1-\lambda),\lambda/(\lambda-1),(\lambda-1)/\lambda\}$.
Checking the $36$ pairs from the first two equalities in the last two gives uniquely
$A_*=-3/32$, $B_*=225$. The fifth equality is also satisfied, since $A_*(B_*-1)/(B_*(A_*-1))=32/375$. The coordinate $a=2401z/(z-225)$ therefore has branch set exactly $\mathscr C$.

We next use the quaternionic height argument of \cite[Section 3]{BB}. Add fine level $V_1(11)$ (the level is prime to $210$), with its universal marked, principally polarized abelian surface, as in \cite[Section 1, Theorem 2.1, Lemma 2.2 and Corollary 2.3]{Buz}. The map to $V$ is finite \'etale, since $V$ has no elliptic points. As in the proof of \cite[Proposition 3.1]{BB}, pass further to the finite \'etale cover parametrizing symmetric rigidified representatives of the polarization and compatible theta data of level four. Keep all components, so that the resulting smooth projective curve $Y$ and its universal marked family are defined over $\Q$. Its map $\pi:Y\to V/W$ is finite, unramified away from $\mathscr C$, with ramification index two over each contact.

After inverting a fixed finite set $S_0$ of rational primes, containing $2$, the curves and abelian family have smooth proper models, the branch sections are disjoint, and the finite map has the same tame ramification along these sections. One may ensure the latter by spreading out the finite \'etale maps and the quotient map by $W$, including its inertia loci, and inverting $|W|$. If $a\in\mathbb P^1(\Q)\setminus\mathscr C$, choose a closed point $y$ of the fibre of $\pi$ over $a$ with residue field $L$ of degree at most $\deg\pi$. Outside $S_0$ and away from the contact sections the fibre is \'etale over the valuation ring. At a contact, after unramified base change and strict henselization, the local map has the form $u\mapsto u^2$ in a transverse parameter, up to a unit with a square root there. Its pullback along $a$ is unramified if the normalized contact depth is even, since a square root of an element of even valuation is contained in an unramified extension at an odd prime. It follows that $L/\Q$ is unramified outside $S_0$ and the primes dividing $M_{\mathscr C,S_0}(a)$.

The fibre $A_y$ of the universal abelian family extends to an abelian scheme over $U=\operatorname{Spec}O_L[1/\prod_{p\in S_0}p]$ by properness of the model of $Y$. Let $N_U$ be the product of norms of omitted finite places, and let $\operatorname{rad}$ denote the positive radical. We have
\[
 \operatorname{rad}(N_U|\operatorname{disc}(L)|)
 \mid M_{\mathscr C,S_0}(a)\prod_{p\in S_0}p.
\]
Since $\pi(y)$ is rational, for every $\tau\in\Gal(\overline\Q/\Q)$ the conjugate marked surface is related to $A_y$ by an Atkin--Lehner action. This gives an $\mathcal O$-linear isogeny $\tau^*A_y\to A_y$: quotient by the kernel attached to a two-sided ideal of $\mathcal O$ and compose with the marked isomorphism, exactly as in \cite[Lemma 3.2]{BB}. Fix a real quadratic subfield of $B$ (for instance $\Q(\sqrt{210})$, which embeds since none of the ramified primes of $B$ splits in it). Its action is defined over $L$ and the isogenies commute with it. Thus $A_y$ is of $\mathrm{GL}_2$-type with $G_\Q$-isogenies in the sense of \cite[(7.1)]{vKK23}. Theorem 7.1(i) of that paper, with the refinement immediately following it to exponent $\max\{24,5\dim A_y\}=24$, gives, for the stable Faltings height,
\[
 h_F(A_y)\ll \operatorname{rad}(N_U|\operatorname{disc}(L)|)^{24}
 \ll M_{\mathscr C,S_0}(a)^{24}.
\]
The implied constants are uniform because the field degree is bounded.

Finally the theta-null height comparison in \cite[proof of Proposition 3.1]{BB} applies to this family: the theta-null morphism $Y\to\mathbb P^{15}$ is nonconstant on every geometric component, since a theta-null point determines finitely many polarized surfaces, each with countably many $\mathcal O$-actions and finitely many level and theta choices. Hence its hyperplane pullback is ample. The same comparison of ample heights and of theta and stable Faltings heights gives
\[
 h(a)\ll 1+\max\{0,h_F(A_y)\}.
\]
This proves \eqref{eq:height-input23} for $\mathscr C$. A fixed projective change preserves normalized contact depths outside its coefficient and determinant primes, by applying both it and its inverse to primitive homogeneous coordinates, and changes the height by $O(1)$. Enlarging the exceptional set absorbs only a fixed product of primes in the constant. This proves the lemma.
\end{proof}

The set $\mathcal T$ below is the inverse image of $\mathscr C$ under $a=2+1/t$; we include the fixed coordinate-change exceptions in $S_{\rm geom}$.

For $p$ outside a fixed set, an odd contact of $\beta$ must be finite, since a pole of $X$ gives $v_p(\beta)=2v_p(X)$, which is even. At a finite contact of $\beta$, exactly one of the factors for $0,1,2401,-343/32$ in $r_0$ has positive odd valuation, and the extra factor $2\beta-1$ is a unit. The scalar tests, if imposed at every such odd contact outside the fixed height set, therefore give $M_{\mathscr C,S_{\rm ht}}(\beta)^{48}\mid z$. By \eqref{eq:height-input23} this implies the initial bound
\begin{equation}\label{eq:scalarheight}
 h(\beta)\le S_*\sqrt{|z|}
\end{equation}
with a fixed constant $S_*>0$. All statements so far are independent of the choice of the integer $M$.

\subsection{Two ordinary sources and the coefficient-five cover}\label{subsec:cover}

Write
\begin{equation}\label{eq:Rtrace}
\begin{aligned}
 R&=\frac12\Tr_{K/\Q}\bigl(x(N)+x(T)+x(Z)\bigr)>0\ \t{and}\ 
 B_{\rm ind}&=\max\{|n|,|t|,|z|\}.
\end{aligned}
\end{equation}
Every nonzero point of $\Z P$ is a double and has a nonzero square abscissa, by $x([2]V)=((x(V)^2+a^2)/(2y(V)))^2$. Hence the trace is positive. The aggregate trace-height estimate of \cite[Lemma 3.1]{Sun38}, with the fixed point $P$ on our normalized curve and three summands, is
\begin{equation}\label{eq:traceheight}
 B_{\rm ind}^2\le C_Rh(R)+C_0.
\end{equation}
Let $\rho=\kappa r$, where the fixed positive integer $\kappa$ is chosen in Section~\ref{sec:fixed}.  Put
\begin{equation}\label{eq:scale}
 L_\rho=1+\rho^2,\qquad
 f_\rho(T)=5L_\rho\frac{T^2+\rho}{T^2+L_\rho\rho},\qquad
 b_j(\rho)=5j(1+\rho)\quad(j=1,2,3).
\end{equation}
Choose one of the three finite branches
\begin{equation}\label{eq:Ashift}
 A=f_\rho(R+b_j(\rho))^2.
\end{equation}
Its numerator and denominator must be nonzero.  For arbitrary accepted rational inputs, $A$ is a nonzero rational square; on the integer completeness branch, $\rho>0$ and $A>25$.

Put
\begin{equation}\label{eq:Tset}
 \mathcal T=(0,-1/2,-1,1/2399,-32/407)=(\theta_0,\ldots,\theta_4).
\end{equation}
Choose a sufficiently small positive rational square $a_*$ so that the twenty-five numbers $a_*\theta_j-\theta_i$ are distinct (it suffices that $a_*$ times the largest root difference be smaller than the smallest nonzero root difference), and so that for $-7/10<b_*<-3/5$ all $a_*\theta_j+b_*$ have absolute value between $32/407$ and $1$. We next fix $b_*$ in that interval and $\theta_{10}\in(-9/10,-4/5)$ by the construction below. Set
\[
\begin{gathered}
 \theta_{5+j}=a_*\theta_j+b_*\quad(0\le j\le4),\\
 \mathcal T_L=\mathcal T\cup\{\theta_{10}\},\ \mathcal T_N=a_*\mathcal T+b_*,\
 \mathcal T_*=\mathcal T_L\cup\mathcal T_N.
\end{gathered}
\]
The indices $0,\ldots,10$ enumerate the eleven roots, and $\mathcal T_*^\times=\mathcal T_*\setminus\{0\}$. All roots are distinct; the maximum positive ratio of nonzero roots is less than $16$ and the maximum absolute ratio is at most $2399$. The height estimate of Lemma~\ref{lem:fivecontact} applies to both $\mathcal T$ and $\mathcal T_N$.

For each pair $(i,j)$ with $0\le i,j\le4$, choose a distinct fixed odd prime $\ell_{ij}>11$ outside the supports of the original coefficients and differences, $a_*$ and the nonzero differences between the twenty-five numbers just displayed, also excluding $37$ and $2399$. By weak approximation choose $b_*$ in its prescribed real interval with
\[
 v_{\ell_{ij}}(b_*+a_*\theta_j-\theta_i)=1.
\]
At $\ell_{ij}$ every other difference between the two copies is a unit; the within-copy differences are also units. Next choose ten distinct additional primes $m_i>11$, outside the supports of all coefficients and differences of the first ten roots and all previously selected primes, also excluding $37$ and $2399$. Choose $\theta_{10}$ in its indicated interval, with $v_{m_i}(\theta_{10}-\theta_i)=1$ and with residue different from all first ten roots at every $\ell_{ij}$. This is again finite rational weak approximation. At $m_i$ every other difference is a unit. All these choices are made once and for all. At each of these thirty-five private coefficient primes its assigned new within-scale difference has valuation one and all the other within-scale differences have valuation zero. For the primes $\ell_{ij}$ this follows from the distinctness modulo $\ell_{ij}$ of the twenty-five offsets $a_*\theta_j-\theta_i$, the unit within-copy differences, and the subsequent avoidance condition on $\theta_{10}$. For the primes $m_i$ the first ten roots are pairwise distinct modulo $m_i$. These choices require only finitely many rational congruences, together with open real intervals, so weak approximation applies. The thirty-five primes are included in the fixed preparation core. Their independently prescribed common norm characters will realize the desired internal blocks in Section~\ref{sec:selmer}.

Define
\[
\begin{aligned}
 F_{11}(V)&=\prod_{\theta\in\mathcal T_*}(V-\theta),\qquad F_{10}(V)=F_{11}(V)/V,\\
 g_G(V)&=\frac{\prod_{\theta\in\mathcal T_*\setminus\mathcal T_G}(V-\theta)}{(V-3)^{|\mathcal T_*\setminus\mathcal T_G|}}\quad(G=L,N).
\end{aligned}
\]
For one free rational $\eta$, set
\begin{equation}\label{eq:t0t1}
 t_0=\eta,\qquad t_1=A\eta,
\end{equation}
and
\begin{equation}\label{eq:R0R1}
 R_0=\frac{F_{11}(\eta)}{(\eta-3)^{12}},\qquad
 R_1'=A^{-10}\frac{F_{10}(A\eta)}{(A\eta-3)^{12}}.
\end{equation}
For every ordinary test $D_i$ of tag $k_i$, put
\begin{equation}\label{eq:normalized-tests}
 \widetilde D_{j,i}=\frac{D_i}{(t_j-3)^{2k_i+1}}\qquad(j=0,1).
\end{equation}
Require $\eta R_0R_1'\ne0$ and $t_0,t_1\notin\mathcal T_*\cup\{3\}$. These are finite rational inequations. Both normalized slopes of both lists are included at each ordinary source, but with the group gate $g_G(t_i)$ for group $G$ at source $i$, as specified below.

The three-source covering is
\begin{equation}\label{eq:threecover}
 -5R_1'z_c=u_1^2,\qquad -R_0(z_c-1)=u_0^2,\qquad r(z_c+3)=u_s^2.
\end{equation}
Use $u_1$ as the one structural coordinate, compute $z_c=u_1^2/(-5R_1')$, and leave $u_0,u_s$ as finite roots.  The local merger of Section~\ref{sec:merger}, with
\begin{equation}\label{eq:sources}
 (a_s,a_0,a_1)=(r,-R_0,-5R_1'),
\end{equation}
produces a single rational argument $B_\Phi$ for the pole test.  Its scalar list consists of the ten $G_i$. There are twelve tests in the Pell list and six in the input list, hence thirty-six labelled occurrences after the two slope normalizations in \eqref{eq:normalized-tests}. Each of the two ordinary sources contains all thirty-six occurrences, with its own source-dependent group gates. The reciprocal-trace product therefore has $2\cdot36+10=82$ factors, counted with repetitions; none is a new unknown.

\subsection{The square-denominator test}\label{subsec:BB}

For nonzero $B_\Phi$ put
\begin{equation}\label{eq:bdef}
 b=112B_\Phi.
\end{equation}
The terminal equation is
\begin{equation}\label{eq:BB}
 z_p^2=(1-b)(s_p^4-b^2)(t_p^4-b^2).
\end{equation}
Here $s_p,t_p$ are the two free rational parameters, while $z_p$ is a finite algebraic choice and the zero root is allowed.  Bhargava and Burungale \cite[Lemma 2.2]{BB} prove that if
\begin{equation}\label{eq:BBconditions}
 0<b<1,\qquad v_2(b)\ge3,
\end{equation}
the positive reduced denominator of $b$ is a square, and the positive squarefree representative of $[b]$ is $7$ modulo $8$, then \eqref{eq:BB} has a rational solution.  We verify these conditions on the integer completeness branch.

The soundness implication is elementary.  If $v_p(b)$ is negative and odd, then $1-b$ has odd valuation.  In each quartic difference the two terms have unequal valuations, one a multiple of four (or $+\infty$ for a zero parameter) and the other congruent to two modulo four; hence each quartic difference has finite even valuation, contradicting \eqref{eq:BB}.  Thus the terminal equation excludes every exterior negative odd valuation of $B_\Phi$.

\section{Fixed sets, multipliers and quantifiers}\label{sec:fixed}

Choose a fixed preparation core $S_{\rm core}$ containing $S_{\rm geom}$, all bad and ramified carrier primes, all fixed local-comparison and contact coefficient exceptions (including the denominators and nonzero pairwise differences of the finite scalar contacts and the extra zero $1/2$ of $2\beta-1$), all primes at most $\max\{10^{16},k_L+1\}$, the supports of the coefficients, nonzero differences and normalizer differences of $\mathcal T_*$, the supports of the fixed nonzero roots and their nonzero ratios, the private coefficient primes, the affine change to $\mathcal T_N$, the differences of distinct nonzero-root ratios, and the supports of all nonzero $25\theta-\theta'$ for $\theta,\theta'\in\mathcal T_*$ .  These finite data are fixed before $M$.  Put
\begin{equation}\label{eq:Omega-kappa}
 \Omega=\prod_{q\in S_{\rm core}}q\ \ \t{and}\ \ 
 \kappa=\prod_{\substack{q\in S_{\rm core}\\q\ne2}}q.
\end{equation}
For every core prime put $b_q=1$.  Choose the fixed depths $N_q$ large enough for Lemma~\ref{lem:coreprep}.  For each of the sixteen quadratic-character profiles in $\F_2^4$, choose a fixed prime $q_f$ outside $S_{\rm core}$ with that profile, as in Section~\ref{subsec:normalization}.  Put
\begin{equation}\label{eq:Sht}
 S_{\rm ht}=S_{\rm core}\cup\{q_f:f\in\F_2^4\}.
\end{equation}
All further fixed exceptions required by the height and formal-comparison inputs are included before the choice of the profile primes. The primes $q_f$ are not moved into the preparation core: their odd valuations in $r$ vary with the finite branch. We take the multiplier list in \eqref{eq:rdef} to be explicitly
\[
 \mathcal M=\left\{\pm\prod_{q\in S_{\rm ht}}q^{\varepsilon_q}:\ \varepsilon_q\in\{0,1\}\right\}.
\]
The choice of a member of $\mathcal M$ is a finite disjunction; there is no variable for its index and no valuation test in the polynomial certificate. All its prime factors are in the fixed height-exception set. For every rational input and every allowed branch, multiplication by $\mu\Gamma_0^2$ preserves the valuation parity of $r_0$ outside $S_{\rm ht}$. For an integer input the branch chosen below is a positive integer scalar.

For an integer input, choose the sign and the finite multiplier so that $r>0$, $v_2(r)$ is odd, all other core valuations are even, and the scalar profile-count parities are those of Lemma~\ref{lem:finite-normalization}.  The initial $r_0$ is a nonzero integer for integer $X$, and every multiplier in $\mathcal M$ is an integer, so all its finite valuations are nonnegative. Choose the fixed integer $\Gamma_0$, supported on $S_{\rm core}$, with $2v_q(\Gamma_0)\ge N_q$ there. This fixed square makes $v_q(r)\ge N_q$ at every core prime without changing any squareclass.  Let $\mathcal B$ denote the odd scalar support outside the core.  Then $v_p(\rho)>0$ is odd at every $p\in S_{\rm core}\cup\mathcal B$.  Uniformly over all branches, we have
\begin{equation}\label{eq:rheight}
 h(r)\le5h(\beta)+O(1).
\end{equation}

The order of choices in completeness is important.  We first choose the input and the scalar normalization, then the scalar progression and the shifted Pell roots, then a generic shifted scale $A$, then the denominator primes and finite Selmer graph, then the local comparison neighborhoods and prime-pattern moduli, then the slope $\eta$ and its twenty-one prime factors, then the points $H,U_i$, and finally one point on the auxiliary cover.  Every field and modulus used by the prime-pattern theorem is fixed before its counting parameter tends to infinity.

\section{Finite scalar slopes and an input-dependent unit scale}\label{sec:scale}

The scale and the three shifts are unchanged, using the enlarged ratio set.

\begin{proposition}\label{prop:unit-scale}
Let $\rho\in\Q^\times$, put $L=1+\rho^2$, and define
\begin{equation}\label{eq:Arho}
 f_\rho(T)=5L\frac{T^2+\rho}{T^2+L\rho}\ \ \t{and}\ \  A_\rho(T)=f_\rho(T)^2.
\end{equation}
At every prime $p$ with $v_p(\rho)>0$ odd, the scale is a unit for every rational $T$ if $p\ne5$, and has valuation two at $p=5$.  More precisely, if $m=v_p(\rho)>0$ is odd, then
\begin{equation}\label{eq:Acong}
 f_\rho(T)/5\in1+p^{2m}\Z_p\ \ \t{and}\ \  A_\rho(T)/25\in1+p^{2m}\Z_p.
\end{equation}
If $\rho>0$, then $A_\rho(T)>25$ for every nonzero real $T$.  Moreover,
\begin{equation}\label{eq:Aheight}
 4h(T)-10h(\rho)-2\log30\le h(A_\rho(T))
 \le4h(T)+6h(\rho)+2\log20,
\end{equation}
whenever the displayed rational functions are defined.
\end{proposition}
\begin{proof}
At such a prime $L$ is a unit. The valuations of $T^2$ and $L\rho$ have opposite parity (unless $T=0$, when the identity is immediate), so no cancellation occurs and
\begin{equation}\label{eq:scaleidentity}
 f_\rho(T)/5-1=\frac{\rho^2T^2}{T^2+L\rho}.
\end{equation}
The valuation of the right-hand side is at least $2m$, which proves \eqref{eq:Acong}.  The real assertion follows from $(T^2+\rho)/(T^2+L\rho)>1/L$.

For the height estimate write $\rho=a/b$ and $T=p/q$ in lowest terms, with $b,q>0$, and put $W=a^2+b^2$.  Then
\[
 f_\rho(T)=\frac{5W(bp^2+aq^2)}{b^3p^2+aWq^2}.
\]
The two quadratic forms $U=bp^2+aq^2$ and $V=b^3p^2+aWq^2$ satisfy
\[
 aWU-aV=a^3bp^2\ \ \t{and}\ \ bV-b^3U=a^3bq^2.
\]
Hence $\gcd(U,V)$ divides $|a^3b|$, even if one of the two forms is zero. After multiplication of $U$ by $5W$ the gcd divides $5W|a^3b|$. If $H_\rho=\max(|a|,b)$ and $H_T=\max(|p|,q)$, the two adjugate identities give $\max(|U|,|V|)\ge |a^3b|H_T^2/(3H_\rho^3)$, because $\max\{|a|(W+1),b(1+b^2)\}\le3H_\rho^3$. The numerator and denominator of the unreduced $f_\rho(T)$ are each bounded in absolute value by $20H_\rho^3H_T^2$. Dividing by the gcd proves
\[
 H(f_\rho(T))\ge\frac{H(T)^2}{30H(\rho)^5}\ \ \t{and}\ \ 
 H(f_\rho(T))\le20H(\rho)^3H(T)^2.
\]
Taking logarithms and using $h(A_\rho)=2h(f_\rho)$ gives \eqref{eq:Aheight}.
\end{proof}

\subsection{Explicit input-dependent shifts with controlled height}\label{subsec:shifts}

For the shifted-scale existence argument, suppose $\rho>0$.  For the finite contact-ratio set
\begin{equation}\label{eq:Cratios}
 \mathcal C=\{\theta'/\theta:\theta,\theta'\in\mathcal T_*^\times\},
\end{equation}
one has $\max\mathcal C_{>0}<16$.  In addition, $|d|\le2399$ for $d\in\mathcal C$. For either square root $s$ of $d$, the zeros satisfy $T^2=L_\rho\rho(s-5)/(5L_\rho-s)$. Neither numerator nor denominator vanishes: positive $d$ has $s^2<16$, while for negative $d$ the square root is imaginary. The four roots for each $d$ are distinct and the sets for different $d$ are disjoint. For positive $d$, $|T|^2<9\rho$ follows from $|s|<4$ and $L_\rho/(5L_\rho-4)\le1$. For negative $d$, $|T|^2<10\rho$ follows from $|s-5|=\sqrt{|d|+25}<50$ and $|5L_\rho-s|\ge5L_\rho$. All branch points thus lie in $|T|<4\sqrt\rho$. The poles are even and infinity is unramified.  Consequently the three shifts
\begin{equation}\label{eq:three-shifts}
 b_j(\rho)=5j(1+\rho),\qquad j=1,2,3,
\end{equation}
separate the branch sets.

\begin{lemma}\label{lem:three-shift}
Fix $\rho>0$ and a finite constant squareclass space $V\subset\Q^\times/\Q^{\times2}$.  All but finitely many rational $T$ have a shift $j\in\{1,2,3\}$ for which the classes
\begin{equation}\label{eq:independentclasses}
 [A_\rho(T+b_j(\rho))-d]\ \ \t{with}\  d\in\mathcal C,
\end{equation}
are independent modulo $V$.  For either sign of $\rho\ne0$, uniformly in the three branches on their domains,
\begin{equation}\label{eq:shiftheight}
 h(A_\rho(T+b_j(\rho)))\ge4h(T)-14h(\rho)-O(1).
\end{equation}
\end{lemma}
\begin{proof}
A failure of independence for a fixed shift gives, for some nonempty $I\subseteq\mathcal C$ and some representative $\delta$ of the finite space $V$, a quadratic equation
\[
 Y^2=\delta\prod_{d\in I}(A_\rho(T+b_j)-d).
\]
For a triple of failures, the three quadratic extensions of $\Q(T)$ are independent because the three finite branch sets are disjoint.  The resulting degree-eight fiber product has at least twelve branch points, all inertia groups have order two, and infinity is unramified.  Riemann--Hurwitz gives genus at least $17$.  Faltings' theorem \cite{Faltings} therefore leaves only finitely many rational $T$ for each finite set of choices.  Formula \eqref{eq:shiftheight} follows from \eqref{eq:Aheight} and $h(b_j)\le h(\rho)+\log30$.
\end{proof}

Since $\rho=\kappa r$, equations \eqref{eq:rheight} and \eqref{eq:shiftheight} imply the height comparison needed in the two soundness contradictions.  On the normalized integer branch, at every moving scalar-support prime $p\in\mathcal B$ we have $v_p(\rho)>0$ odd and therefore $A\equiv25\pmod p$.

\begin{lemma}\label{lem:nine-signs}
Let $p>10^{16}$ and let $\lambda_1,\ldots,\lambda_k$ be distinct residues with $k\le21$. Every pattern of $k$ nonzero quadratic-character signs of $u-\lambda_j$ is attained, even after excluding the roots and two more residues.
\end{lemma}
\begin{proof}
Expand $2^{-k}\prod_{j=1}^k(1+\epsilon_j\chi(u-\lambda_j))$. The sum of the nonconstant character-sum bounds is at most $((k-2)2^{k-1}+1)\sqrt p$ (zero for $k=1$). After dividing by $2^k$ and removing at most $k+2$ residues, the lower bound is positive for $p>10^{16}$. This uses only the squarefree-polynomial Weil bound. In particular, if $A\equiv25\pmod p$ outside the fixed coefficient exceptions, it applies to the twenty-one distinct positions $\{0\}\cup\mathcal T_*^\times\cup A^{-1}\mathcal T_*^\times$, with the normalizers excluded. Distinctness at $A=25$ follows from the ratio bound and the fixed exclusions.
\end{proof}

\begin{proposition}\label{prop:position-rays}
Fix distinct integers $c_1,\ldots,c_k$, a Gaussian modulus $H_0$ divisible by $16\cdot7$, and Gaussian unit residues $\varrho_1,\ldots,\varrho_k\pmod{H_0}$ satisfying
\[
 \varrho_j\equiv9\pmod{16}\ \ \t{and}\ \  \varrho_j\equiv1+3i\pmod7,
\]
and, at every other odd prime dividing $H_0$, assume that both $\Nm(1+\varrho_j)$ and $\Nm(1-\varrho_j)$ are units.  Let $K_0$ be the Gaussian ray field of modulus $H_0\Z[i]$, and let $F/\Q$ be a fixed finite Galois extension containing $K_0$ and ramified only at primes dividing $H_0$.  For each $j$, prescribe a conjugacy-invariant subset $\mathcal C_j\subseteq\operatorname{Gal}(F/\Q)$ restricting to the conjugacy class of the ray of $\varrho_j$.

Let $D$ be a conductor multiple for $F^{\rm ab}$, enlarged by any further fixed congruence modulus, with every prime dividing $D$ included in $H_0$. Enlarge $H_0$ to contain all primes up to a fixed $L_1\ge11$ (with compatible ray conditions). Suppose that there is a residue pair $(u_0,w_0)\pmod D$ such that each $b_j=u_0+c_jw_0^2$ is a unit modulo $D$ and
\begin{equation}\label{eq:muj}
 \mu_j(b_j):=
 \frac{\#\{g\in\mathcal C_j:g|_{F^{\rm ab}}=\sigma_{b_j}|_{F^{\rm ab}}\}}
 {[F:F^{\rm ab}]}>0.
\end{equation}
Then, assuming the polynomial Artin count and order-obstruction tail estimate of \cite[Propositions 8.1 and 7.3, and Theorem A.1]{Sun38}, there are arbitrarily large prime patterns
\begin{equation}\label{eq:primepattern}
 p_j=u+c_jw^2,
 \qquad (u,w)\equiv(u_0,w_0)\pmod D,
 \qquad u/w^2\longrightarrow+\infty,
\end{equation}
with the prescribed Artin conditions in $F$.  Their Gaussian generators have the prescribed position-dependent rays and the two reduction orders satisfy the same simultaneous avoidance conclusion as in \cite[Theorem 7.1]{Sun38}.
\end{proposition}
\begin{proof}
In the $W$-trick proof of the Artin count, the estimate is established separately for each admissible residue pair modulo $W$, where $D\mid W$. Retaining only pairs congruent to $(u_0,w_0)$ modulo $D$ changes the singular series to
\[
 \frac1{D^2}\left(\frac D{\varphi(D)}\right)^k
 \prod_j\mu_j(b_j)\prod_{p\nmid D}\beta_p,
\]
where $\beta_p=(p/(p-1))^k\,\Pr_{u,w\bmod p}(p\nmid\prod_j(u+c_jw^2))$. Every local factor is positive by the choice $(u,w)=(1,0)$. For primes not dividing a coefficient difference, the probability is $1-k/p+(k-1)/p^2$, so $\beta_p=1+O_k(p^{-2})$ and the product is strictly positive. No change of the transference estimates is needed; all sums retained are subsets of the original admissible residue pairs, and their error bounds are uniform at that stage.

For a fixed cutoff $L$, put
\[
 T_L=\prod_{L_1<\ell\le L,\,\ell\nmid H_0}\ell,\qquad
 K_L=K_{H_0T_L},\qquad F_L=FK_L.
\]
The Gaussian ray-class exact sequence and the Chinese remainder theorem identify $\Gal(K_L/K_0)$ with $\prod_{\ell\mid T_L}B_\ell$, where $B_\ell=(\Z[i]/\ell\Z[i])^\times$: the units of $\Z[i]$ are already distinguished modulo $16$, so there is no extra unit quotient in this kernel. At a new prime $\ell$, the inertia groups generate its entire $B_\ell$ factor. As $F$ is unramified at those primes, $F\cap K_L=K_0$, so the same product is $\Gal(F_L/F)$. Conjugation acts on each factor by Gaussian conjugation; the image of $b\mapsto b/\overline b$ is $N_\ell=\ker(\Nm:B_\ell\to\F_\ell^*)$, both in the split and inert cases. These subgroups belong to the commutator subgroup. Their common fixed field is $F\Q(\zeta_{T_L})$. Its two factors intersect trivially since they are ramified at disjoint rational finite primes. Taking commutators thus yields
\begin{equation}\label{eq:FLab}
 F_L^{\rm ab}=F^{\rm ab}\Q(\zeta_{T_L})\ \ \t{and}\ \ 
 [F_L:F_L^{\rm ab}]=[F:F^{\rm ab}]\prod_{\ell\mid T_L}|N_\ell|.
\end{equation}
On a prescribed nonzero norm fibre there are $\ell-\chi_{-1}(\ell)$ elements, where $\chi_{-1}(\ell)=(-1/\ell)\in\{1,-1\}$ is the ordinary quadratic character, and at most four violate $\Nm(1\pm\pi)\ne0$: write $\pi=a+bi$ and use $\Nm(1\pm\pi)=1+\Nm(\pi)\pm2a$. For each eligible base element the fibres are independent. Hence the conditional density of the lift at position $j$ is at least
\[
 \mu_j(b_j)\prod_{\ell\mid T_L}\left(1-\frac4{\ell-\chi_{-1}(\ell)}\right).
\]
Here one retains \emph{all} admissible $(u,w)$ classes at each new prime, not just one. The local factors above therefore show that the leading constant is at least $c(\log L)^{-4k}$ for a constant $c>0$ independent of $L$. The ray at $16$ has $v_2(\Nm(1+\pi))=2$ and $v_2(\Nm(1-\pi))=6$, and the ray at $7$ makes both norms units. For the large odd obstruction primes, the retained tail estimate, after dropping all extra ray and congruence restrictions, is
\[
 O\left(\frac{\tau B^3}{L\log L}\right)+O_\tau(B^{3-1/400}),
 \qquad N=B^2,\quad T=\tau B.
\]
First choose $L$ so large that the first error is smaller than half the main-term lower bound on $N/2<u\le N$. This is possible since $(\log L)^{4k-1}/L\to0$. Keep $L$, the fields and all congruences fixed. Then let $B\to\infty$ and let $\tau\to0$ sufficiently slowly, as in the retained Artin proposition, so that the second error is $o(\tau B^3)$ and the Artin asymptotic applies. Such a diagonal choice exists by taking successive fixed values of $\tau$ with sufficiently large thresholds. The remaining positive weighted count gives arbitrarily large prime values, with $u/w^2\to\infty$, and excludes all odd self- and cross-order obstructions. This proves the assertion.
\end{proof}

At an odd prime $\ell$, every nonzero norm fiber in $(\Z[i]/\ell\Z[i])^\times$ has $\ell-\left(\frac{-1}{\ell}\right)$ elements, and at most four make one of the two order norms vanish.  Thus every nonzero prescribed norm has an admissible Gaussian lift for $\ell\ge7$.  At $3$ both norm classes are also possible; at $5$ the two-sided order condition requires a square norm, which is why the small-prime preparation is handled separately.

For a pure Gaussian ray modulus $H_0=16M$ with $M$ odd, the maximal abelian subfield is
\begin{equation}\label{eq:rayab}
 K_0^{\rm ab}=\Q(\zeta_{32M}).
\end{equation}
Here is the group calculation for this assertion. For odd prime-power factors of $M$, the norm map on units is onto and its kernel is the image of $z\mapsto z/\overline z$ (the split case is immediate, and in the unramified quadratic case this follows from surjectivity of the norm on units and counting the conjugation-fixed units). At modulus $16$ the unit group has order $128$. The norm modulo $32$ is well-defined, with image the eight units congruent to $1$ modulo $4$: odd squares give $1,9,17,25$, and adding $2^2$ gives the other four. Its kernel has order $16$ and is generated by the Gaussian units together with the conjugate ratio of $1+2i$, namely $9+4i$ modulo $16$, an element of order four whose cyclic subgroup meets the units trivially. Thus the kernel of the full norm map is generated by the units and the conjugation commutators. The abelian quotient over $\Q$ has degree $16\varphi(M)$. Norm compatibility of Artin reciprocity includes $\Q(\zeta_{32M})$ in the ray field (the norm of $1+16Mz$ is $1$ modulo $32M$); equality follows by the degree computation. Hence in the pure-ray case the abelian compatibility amounts simply to
\begin{equation}\label{eq:normcompat}
 u_0+c_jw_0^2\equiv\Nm(\varrho_j)\pmod{32M}.
\end{equation}

\section{Realizing the cross-scale Legendre block by private primes}\label{sec:cross}

Fix the ten nonzero contacts $\theta_i$ and a rational square $A>16$.  Put
\begin{equation}\label{eq:lambdas}
 \lambda_0=0,
 \quad \lambda_i=\theta_i\ (1\le i\le10),
 \quad \lambda_{10+j}=\theta_j/A\ (1\le j\le10),
\end{equation}
and let $\mathcal C$ be the ratio set in \eqref{eq:Cratios}.  Let $S$ contain the fixed small primes, coefficient primes and nonzero differences between distinct ratios, and let $\mathcal B$ be the finite scalar-support set.  Suppose
\begin{equation}\label{eq:crossindependence}
 [A-c]\quad(c\in\mathcal C)
\end{equation}
are independent modulo the span of $[-1]$ and the prime classes in $S\cup\mathcal B$.

\begin{lemma}\label{lem:private}
For every $c\in\mathcal C$ there is a prime $\ell_c\notin S\cup\mathcal B$ with $v_{\ell_c}(A-c)$ positive and odd, while $v_{\ell_c}(A-c')=0$ for every $c'\ne c$.  The primes $\ell_c$ are distinct, and $A$ is a unit at each of them.
\end{lemma}
\begin{proof}
The nontriviality of the individual class $[A-c]$ modulo the constant span gives a prime of odd valuation outside $S\cup\mathcal B$.  Outside $S$, if $v_\ell(A)<0$ then $v_\ell(A-c)=v_\ell(A)$ is even, while if $v_\ell(A)>0$ then $A-c$ is a unit.  Hence odd valuation forces $A$ to be a unit and $A\equiv c\pmod\ell$.  Since the differences $c-c'$ are units outside $S$, no other $A-c'$ vanishes there.
\end{proof}

Choose an auxiliary positive squarefree denominator $D$ whose nonfixed prime factors avoid the numerators and denominators of the $A-c$, and choose $\Lambda$ clearing coefficients so that the twenty-one prime positions are
\begin{equation}\label{eq:pj}
 p_j=u-D\Lambda^2\lambda_jw^2.
\end{equation}

\begin{proposition}\label{prop:crossblock}
Suppose the remaining finite base conditions for \eqref{eq:pj} are compatible and supported in $S\cup\mathcal B\cup\Supp(D)$.  Then the position-dependent Gaussian-ray prime theorem can realize any prescribed $10\times10$ block of Legendre symbols
\[
 \left(\frac{p_{10+j}}{p_i}\right),\qquad1\le i,j\le10,
\]
while retaining those base conditions and the simultaneous reduction-order avoidance.
\end{proposition}
\begin{proof}
All selected primes are $1$ modulo $4$.  For an old/new pair,
\[
 p_{10+j}-p_i=D\Lambda^2(\theta_i-\theta_j/A)w^2,
 \qquad [\theta_i-\theta_j/A]=[\theta_i][A-\theta_j/\theta_i].
\]
At the private prime $\ell_c$ corresponding to $c=\theta_j/\theta_i$, the desired cross-edge bit contains the freely prescribed bit $(p_i/\ell_c)$ with coefficient one.  The coincident old/new positions at a fixed $\ell_c$ form a matching, so no two requested cross edges compete for the same endpoint constraint.  With $w_0=1$, the distinct cluster residues are affine linear functions of $u_0$; they form at most twenty-one distinct positions. The proof of Lemma~\ref{lem:nine-signs} applies to any such positions, since the private primes exceed the stated bound. Prescribe the character of each matching cluster to compensate for the already known contributions of $D\theta_i$ and all other factors of $A-c$, including its sign. The two endpoint values have the same residue, as reciprocity requires. The private prime divides no other $A-c'$, so these prescriptions do not alter the other cross edges.  At every other factor prime of $A-c$ take $w_0=0,u_0=1$, except where a previously prescribed condition contributes a known offset.  The Chinese remainder theorem combines the finitely many choices, and Proposition~\ref{prop:position-rays} realizes the resulting global prime pattern.
\end{proof}

\section{A uniform coefficient-five Selmer construction}\label{sec:selmer}

Throughout this section $R_1$ denotes the modified source $R_1'$.  For positive $r,R_0,R_1$ consider
\begin{equation}\label{eq:coefficient-five-cover}
 -5R_1z=u_1^2,\qquad -R_0(z-1)=u_0^2,\qquad r(z+3)=u_s^2.
\end{equation}
It maps to
\begin{equation}\label{eq:Ed}
 E_d:y^2=x(x-d)(x+3d),
 \qquad d=5rR_0R_1,
 \qquad x=dz,
 \qquad y=du_1u_0u_s.
\end{equation}
In Kummer coordinates $([x+3d],[x-d])$ the required class and one torsion translate are
\begin{equation}\label{eq:Gamma-gamma}
 \Gamma=([5R_0R_1],[-5rR_1])\ \ \t{and}\ \ 
 \gamma=([15R_0R_1],[R_0]).
\end{equation}
Their product is $(3,-d)$, the class of $(-3d,0)$.

\subsection{The local equations}\label{subsec:local-equations}

For an odd prime $p>5$ put
\begin{equation}\label{eq:profile}
 f(p)=(s_p,\lambda_p,t_p,\phi_p)
 =\left(\left[\frac{-1}{p}\right],\left[\frac3p\right],\left[\frac2p\right],\left[\frac5p\right]\right)\in\F_2^4,
\end{equation}
where a bracket is $0$ for a quadratic residue and $1$ for a nonresidue; the notation $\chi_a$ for a bit below has the same convention.  Let $d>0$ be odd and squarefree with $d\equiv17\pmod{24}$, and list its prime divisors as $q_1,\ldots,q_n$, including $5$. At $5$ use $(s,\lambda,t,\phi)=(0,1,1,0)$, with the unused last entry set to zero. Write $s,\lambda,t$ also for the corresponding column vectors, $D_a$ for the diagonal matrix with entries of a vector $a$, and $\mathbf1$ for the all-ones vector. All matrix operations below are over $\F_2$. Define the directed Legendre Laplacian $K$ by
\begin{equation}\label{eq:Kmatrix}
 K_{ij}=\left[\frac{q_j}{q_i}\right]\ (i\ne j)\ \ \t{and}\ \ 
  K_{ii}=\sum_{j\ne i}K_{ij}.
\end{equation}
Then
\begin{equation}\label{eq:reciprocity-matrix}
\begin{gathered}
 K\mathbf1=0,\qquad K+K^T=ss^T+D_s,\qquad K^T\mathbf1=s,\\
 \mathbf1^Ts=0,\qquad \mathbf1^T\lambda=1,\qquad \mathbf1^Tt=0.
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:local-equations}
The subgroup of $\Sel_2(E_d/\Q)$ with positive second Kummer coordinate is the solution space, in $(u,v,\delta,\epsilon)\in\F_2^{2n+2}$, of
\begin{gather}
 Ku+D_\lambda v=\delta\lambda+\epsilon t,
\  (K+D_s)v=\epsilon t,\label{eq:selmer1}\\
 \epsilon+(s+\lambda)^Tv=0,\label{eq:selmer2}\\
 \epsilon=\delta+s^T(u+v),
 \ (s+t)^Tu+t^Tv=0.\label{eq:selmer3}
\end{gather}
The corresponding Kummer pair is
\begin{equation}\label{eq:kummerpair}
 \left(2^\epsilon3^\delta\prod_iq_i^{u_i},\;2^\epsilon\prod_iq_i^{v_i}\right).
\end{equation}
This subgroup has index two in the full Selmer group.
\end{lemma}
\begin{proof}
The real Kummer image has positive first coordinate; the torsion class $(3,-d)$ changes the sign of the second. Thus the subgroup with both coordinates positive has index two. At a good odd prime the local Kummer image is the unramified subgroup; outside $2,3$ and the primes dividing $d$ both valuation parities are zero. At a prime $q_i>3$ dividing $d$, the local quotient by twice the group has order four. The torsion classes $(d,1)$ and $(3,-d)$ have independent valuation vectors $(1,0)$ and $(0,1)$, so generate the entire local image. Dividing the proposed pair by their powers $u_i,v_i$ and taking the remaining unit Legendre symbols gives the two equations in \eqref{eq:selmer1}.

At $3$ the parameter $d$ is a nonsquare unit and $-d$ is a square. The same two torsion classes generate the local image $\Q_3^\times/\Q_3^{\times2}\times\{1\}$. In particular the second coordinate has even $3$-valuation; its unit character is zero exactly when \eqref{eq:selmer2} holds, using $(q/3)=(-3/q)$. At $2$, $d\equiv1\pmod8$ is a square; the local curve is a square rescaling of $E_1$. Its Kummer image has order eight (the index of doubling on a one-dimensional $2$-adic group with four rational two-torsion points). Three independent classes are
\[
 (3,-1),\qquad(6,2),\qquad(5,5).
\]
The first is torsion, the second comes from $(3,6)$ and the third from $x=1/4$, for which $y^2=-39/64$ is a $2$-adic square. Both $2$-valuation parities must equal $\epsilon$. Writing each odd unit as $(-1)^a5^b$ modulo squares, the first coordinate of \eqref{eq:kummerpair} has exponents $(\delta+s^Tu,\delta+t^Tu)$ and the second has exponents $(s^Tv,t^Tv)$. Comparing with the displayed basis gives exactly \eqref{eq:selmer3}. This accounts for all places and proves the equivalence.
\end{proof}

\begin{lemma}\label{lem:rankcriterion}
Suppose a solution of \eqref{eq:selmer1}--\eqref{eq:selmer3} with $\epsilon=1$ is specified.  If
\begin{equation}\label{eq:rankcriterion}
 \operatorname{rank}K=n-1\ \ \t{and}\ \ 
 \lambda\notin\operatorname{Im}K,
\end{equation}
then $\dim_{\F_2}\Sel_2(E_d/\Q)=3$.
\end{lemma}
\begin{proof}
Subtract the specified solution from any other solution with $\epsilon=1$ and solve the homogeneous system with $\epsilon=0$.  Put $N=K+D_s$.  In view of \eqref{eq:reciprocity-matrix},
\[
 N=K^T(I+\mathbf1s^T)\ \ \t{and}\ \ (I+\mathbf1s^T)^2=I.
\]
Hence $\ker N$ is a line.  If $l$ spans $\ker K^T$, then $v_0=(I+\mathbf1s^T)l$ spans $\ker N$ and $(s+\lambda)^Tv_0=\lambda^Tl=1$, because $\lambda\notin\operatorname{Im}K$.  Thus \eqref{eq:selmer2} forces $v=0$.  The first equation gives $Ku=\delta\lambda$, so $\delta=0$ and $u\in\langle\mathbf1\rangle$.  The positive subgroup has dimension two, and adjoining the second-sign torsion class gives dimension three.
\end{proof}

\subsection{Finite scalar normalization}\label{subsec:normalization}

Use the four distinguished profiles
\begin{equation}\label{eq:four-profiles}
 f_1=(0,0,1,0),\quad f_2=(0,1,0,0),\quad f_3=(0,0,0,1),\quad f_4=(1,1,1,1).
\end{equation}
For every profile $f\in\F_2^4$ choose a sufficiently large fixed prime $q_f$ of that profile outside all fixed exceptional primes.

\begin{lemma}\label{lem:finite-normalization}
There is a fixed finite set of positive rational multipliers such that every positive rational scalar can be multiplied by one of them to obtain $r$ with
\begin{equation}\label{eq:r-squareclass}
 [r]=\left[2\prod_{p\in\mathcal B}p\right],
\end{equation}
where $\mathcal B$ is disjoint from the exceptional set and the number of primes of each profile in $\mathcal B$ is odd exactly for the four profiles in \eqref{eq:four-profiles}.  In particular,
\begin{equation}\label{eq:r-local}
 [r]_2=14,
 \qquad [r]_3=1,
 \qquad [r]_5=3.
\end{equation}
Moreover, $\mathcal B$ can be partitioned into four nonempty sets $G_g$ whose profile sums are $f_g$.
\end{lemma}
\begin{proof}
Toggle the valuation parity at every fixed exceptional prime, making it even except at $2$, and then toggle the exponent of the fixed prime $q_f$ whenever the parity of the number of primes of profile $f$ differs from the prescribed parity.  Only finitely many multipliers occur.  The total profile sum of $\mathcal B$ is $(1,0,0,0)$, which gives \eqref{eq:r-local}.  Start each $G_g$ with one prime of the corresponding distinguished profile and distribute the remaining primes in profile-pairs.
\end{proof}

\subsection{The finite certificate}\label{subsec:certificate}

The compressed graph has twenty-seven vertices ordered as
\begin{equation}\label{eq:15vertices}
 5,B_1,B_2,B_3,B_4,D_0,I_0,\ldots,I_{10},J_1,\ldots,J_{10}.
\end{equation}
The four scalar profiles, the profile $(1,0,1,1)$ at $D_0$, the zero contact profiles and the edges incident to the first six vertices are as follows. Write $W(i,j)$ for the Legendre bit with denominator $i$ and numerator $j$, with reverse edge $W(j,i)=W(i,j)+s_is_j$. The scalar--scalar edges are zero, the four scalar--$D_0$ edges form an even vector $e$, the $D_0$--contact edges are one, and the edges from $5$ are the $\phi$ entries. The two sets of five original roots and the dummy have old internal block $O_* =\operatorname{diag}(O,O,0)$, where
\begin{equation}\label{eq:O}
 O=\begin{pmatrix}0&1&1&1&1\\1&0&1&1&0\\1&1&0&1&1\\1&1&1&0&0\\1&0&1&0&0\end{pmatrix}.
\end{equation}
The new internal block is the minor of $O_*$ on $1,\ldots,10$, and $W(I_0,J_j)=(O_*)_{0j}$. The scalar-to-contact rows restricted to $I_0,\ldots,I_4,J_1,\ldots,J_4$ are
\begin{center}
\begin{tabular}{c|cc}
 & $e_4=0$ & $e_4=1$\\\hline
$B_1$&011101001&011010000\\
$B_2$&011000111&000001101\\
$B_3$&001011000&111101110\\
$B_4$&001110110&100100011
\end{tabular}
\end{center}
Toggle the $I_4$ entry in rows $g=1,2,3$ when $e_g=1$. All twelve added entries in each row are zero. The remaining $10\times10$ cross blocks, indexed by $(I_1,\ldots,I_{10})$ and $(J_1,\ldots,J_{10})$, are given row by row in the following table. Each pair of adjacent ten-bit words specifies two consecutive rows.
\begin{center}\small
\begin{tabular}{c|l}
$e$&Rows of $W(I_i,J_j)$\\\hline
\texttt{0000}&\texttt{0100010000 1011000001}\\ &\texttt{1001110011 0101101011}\\ &\texttt{0010011100 0111111000}\\ &\texttt{0011000101 1111101000}\\ &\texttt{0000010010 1010101101}\\\hline
\texttt{0011}&\texttt{1000000100 0001010011}\\ &\texttt{1110001101 0100010011}\\ &\texttt{0001000100 0000000110}\\ &\texttt{0000111100 0111000001}\\ &\texttt{1010100010 1111101011}\\\hline
\texttt{0101}&\texttt{0101010100 0001100110}\\ &\texttt{0000111010 1101000010}\\ &\texttt{1001000011 1011101001}\\ &\texttt{0010110010 1011110001}\\ &\texttt{0000110011 0010101111}\\\hline
\texttt{0110}&\texttt{1010011110 0011111010}\\ &\texttt{1011001011 1001010001}\\ &\texttt{1101001110 1101101001}\\ &\texttt{0110101011 0110011011}\\ &\texttt{1000011001 0011001111}\\\hline
\end{tabular}
\end{center}
\begin{center}\small
\begin{tabular}{c|l}
$e$&Rows of $W(I_i,J_j)$ (continued)\\\hline
\texttt{1001}&\texttt{1101011010 0110010111}\\ &\texttt{0001000111 1110011100}\\ &\texttt{1000101111 1101101010}\\ &\texttt{0101001111 0100100000}\\ &\texttt{0001110001 0001110010}\\\hline
\texttt{1010}&\texttt{1001100111 0011101000}\\ &\texttt{1101001101 1111110110}\\ &\texttt{1010111010 1101001101}\\ &\texttt{1101010110 0010100101}\\ &\texttt{0110111010 0110110101}\\\hline
\texttt{1100}&\texttt{1101000100 1000001000}\\ &\texttt{1111101101 1000011001}\\ &\texttt{1010110000 1110000010}\\ &\texttt{1001110101 0011110011}\\ &\texttt{0001101111 1101011100}\\\hline
\texttt{1111}&\texttt{1111000101 0100100011}\\ &\texttt{1101101111 0000011000}\\ &\texttt{0111001011 0000001001}\\ &\texttt{1001100010 0111111101}\\ &\texttt{0011010100 1100100111}\\\hline
\end{tabular}
\end{center}
\begin{lemma}\label{lem:certificate}
For all eight even $e$, $\operatorname{rank}K=26$ and $\operatorname{rank}[K\mid\lambda]=27$. Moreover
\begin{equation}\label{eq:target-vector}
 u^*=\mathbf1+\mathbf1_{\{B_1,\ldots,B_4\}},\quad
 v^*=\mathbf1_{\{D_0,I_0,\ldots,I_{10}\}},\quad
 \delta^*=\epsilon^*=1
\end{equation}
satisfies Lemma~\ref{lem:local-equations}.
\end{lemma}
\begin{proof}
Each cross block has even row sums and its column sums plus the row $W(I_0,J_j)$ are all one. Direct substitution gives the two vector and three scalar equations of Lemma~\ref{lem:local-equations}. For explicit reproducibility, form $K$ from $W$ by replacing its diagonal with the row parities. Encode each row as a binary integer with column $j$ of weight $2^j$ (starting at $0$). For each row, repeatedly XOR it with the stored row having the same highest set bit; if no such row exists store it at that bit. Count the stored rows, and repeat with the augmented column. For each of the eight displayed blocks the counts are $26$ and $27$, respectively. 
\end{proof}

The block $O$ is obtained from the original five roots with the fixed contact characters
\begin{equation}\label{eq:contact-profile}
 \chi_{-1}=\chi_2=\chi_3=\chi_5=\chi_{2399}=\chi_{11}=\chi_{37}=0,\qquad \chi_7=1,
\end{equation}
and total denominator bit one, as follows by factoring their differences: the only nonzero difference bits are those of $(\theta_1,\theta_4)$ and $(\theta_3,\theta_4)$. For the translated copy the differences are multiplied by the fixed square $a_*$, giving the identical $O$. At the private fixed coefficient primes constructed after \eqref{eq:Tset}, take the common residue of all positions to have the character needed to make each between-copy and dummy difference bit one. These choices are independent because each private prime occurs in exactly its assigned difference to odd exponent and no other within-scale difference. All selected contacts are $1$ modulo $4$, so reciprocity converts the common norm character at such a fixed prime into its required character at each contact. The desired between-copy or dummy edge is zero, hence the corresponding difference bit is one after adding the denominator bit. Norm characters at the private coefficient primes can be chosen after all the other coefficient-prime norm characters have been fixed. At any remaining fixed coefficient prime, other than those with prescribed characters, use common norm one. Thus the full internal block is $O_*$, the new internal block is its minor because $A$ is a square, and the zero-contact cross row is its first row. All other cross entries remain free by Proposition~\ref{prop:crossblock}.

\subsection{Expansion by auxiliary denominator primes}\label{subsec:expansion}

\begin{lemma}\label{lem:eliminations}
Let $K$ be a directed Legendre Laplacian with $K+K^T=ss^T+D_s$.
\begin{enumerate}
\item Add a profile-zero vertex joined to exactly two vertices $i,j$.  Eliminating that vertex and one of $i,j$ identifies the two coordinates.  Reversing this elimination increases both $\operatorname{rank}K$ and $\operatorname{rank}[K\mid\lambda]$ by two.
\item Add a profile-zero vertex joined to exactly three vertices $i,j,k$.  Eliminating it toggles exactly the three undirected edges $ij,ik,jk$.  Reversing this elimination increases both ranks by one.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion the enlarged block has the form
\[
 \begin{pmatrix}K+\operatorname{diag}(b)&b\\b^T&0\end{pmatrix}\ \ \t{with}\ \
  b=e_i+e_j,
\]
where the last coordinate is the new vertex $a$. To describe its kernel, the last row imposes $x_i=x_j$. Add rows $i$ and $j$ to eliminate $x_a$, then use either of those two original rows to solve uniquely for $x_a$. The other rows and the sum row are exactly the directed Laplacian of the identified graph, with the incident bits added in $\F_2$. Its diagonal entries are again the row sums. The same calculation works with an augmented column, whose entry at $a$ is zero because the auxiliary profile is zero: the entries at $i,j$ are added, and the auxiliary coordinate is still uniquely determined. Thus the kernel dimensions (also for the augmented matrices, viewed as linear maps with an additional input coordinate) are unchanged by contraction, while the number of rows and ordinary columns decreases by two. This proves both rank assertions. In particular all four profile entries are added when identifying the two vertices. For the second assertion use $b=e_i+e_j+e_k$ and lower-right entry $1$. Solving for the auxiliary coordinate gives the Schur complement $K+\operatorname{diag}(b)+bb^T$, which toggles exactly the three off-diagonal edges (in both directions) and preserves the Laplacian row-sum rule. The zero entry of the augmented column at $a$ leaves that column unchanged on the retained vertices. Both ranks decrease by one under elimination.
\end{proof}

\begin{theorem}\label{thm:uniform-selmer}
Let $r$ have the normalized scalar squareclass of Lemma~\ref{lem:finite-normalization}.  A finite collection of denominator primes and a prescription of quadratic characters for twenty-one distinct contact primes can be chosen, before the contacts themselves, with the following properties.  The denominator is
\begin{equation}\label{eq:D}
 D=2D_0\prod_{a\in\mathcal A}a,
 \qquad D_0\equiv83\pmod{120},
 \qquad D_0\equiv1\pmod p\quad(p\in\mathcal B),
\end{equation}
where every $a\in\mathcal A$ has profile zero.  Every contact has the fixed profile \eqref{eq:contact-profile}, has nonresidue character at $D_0$, and residue character at every $a\in\mathcal A$.  If positive raw sources satisfy
\begin{equation}\label{eq:rawsquareclasses}
 [R_0]=\left[D\prod_{i=0}^{10}I_i\right]\ \ \t{and}\ \  [R_1]=\left[\prod_{j=1}^{10}J_j\right]
\end{equation}
with the complete prescribed characters, then
\[
 \gamma\in\Sel_2(E_{5rR_0R_1}/\Q)\ \ \t{and}\ \ 
 \dim_{\F_2}\Sel_2(E_{5rR_0R_1}/\Q)=3.
\]
All denominator primes may avoid any specified finite set known at the time of their selection.
\end{theorem}
\begin{proof}
Partition $\mathcal B$ into the four nonempty groups $G_g$ of Lemma~\ref{lem:finite-normalization}. Choose $D_0$ by the Chinese remainder theorem and Dirichlet's theorem, outside the prescribed finite set and $\mathcal B$. We have $W(p,D_0)=0$ and $W(D_0,p)=s_p$ for $p\in\mathcal B$. Hence the Legendre bit of the unit squareclass of $r$ at $D_0$ is zero: $[2/D_0]=1$ as a bit and $\sum_{p\in\mathcal B}s_p=1$.

Choose one representative in each group. For each other scalar vertex add a profile-zero denominator auxiliary joined to that vertex and the representative, and to no other vertices. In particular its edges to $5$, $D_0$, all contacts and all other auxiliaries are zero. The first operation of Lemma~\ref{lem:eliminations} contracts these edges, adding profiles and summing incident bits. The resulting four scalar profiles are \eqref{eq:four-profiles}, and their mutual edges are symmetric because only the fourth has $s=1$. For every nonzero mutual edge, add a degree-three profile-zero auxiliary joined to the corresponding two physical representatives and to $D_0$, with all other bits zero. Eliminating these auxiliaries after the contractions toggles the specified mutual edge and both corresponding scalar--$D_0$ bits. Thus the final vector $e$ is even and the resulting scalar--scalar block is zero.

These prescriptions can be realized before any contact prime is chosen: each new auxiliary is selected $1$ modulo $120$, with its required nonzero residues (square or nonsquare) modulo each scalar prime and $D_0$, and square residues modulo all earlier auxiliaries. All moduli are coprime and all reciprocity signs involving a profile-zero prime are trivial. Dirichlet's theorem supplies infinitely many primes for each step, so each can avoid any finite set already specified. In particular each auxiliary has $(r/a)=1$, because it is linked to exactly two scalar vertices and $[2/a]=0$ as a bit.

To lift the target equations, put $k_i$ equal to the parity of the number of auxiliaries incident to the physical scalar vertex $p_i$. Prescribe its twenty-one scalar--contact entries with row parities
\begin{equation}\label{eq:rowparities}
 \sum_{j=0}^{10}W(p_i,I_j)=t_i+k_i,
 \qquad \sum_{j=1}^{10}W(p_i,J_j)=\lambda_i+\phi_i.
\end{equation}
In each group require their column sums to be the twenty-one entries of the corresponding compressed certificate. Each degree-two auxiliary contributes two incidences within its group; each degree-three auxiliary contributes one incidence in each of its two groups, exactly the toggle of $e$ in those groups. Thus the group sums of the row parities are $t_g+e_g$ and $\lambda_g+\phi_g$, which are precisely the parities in the displayed certificate table. For a rectangular binary matrix, row and column parities with matching total always have a solution: assign all entries except the last row and column, then fill the last column and row to meet the margins; the last corner is compatible by equality of the totals. Use this separately for the eleven old columns and ten new columns.

For the physical graph set $\mathcal C_0'=\{D_0\}\cup\mathcal A\cup\{I_0,\ldots,I_{10}\}$, and take $u^*=\mathbf1+\mathbf1_{\mathcal B}$, $v^*=\mathbf1_{\mathcal C_0'}$, $\delta=\epsilon=1$. These represent $\gamma=([15R_0R_1],[R_0])$ by \eqref{eq:rawsquareclasses}, because the first coordinate contains $2$, $3$, $5$ and all the denominator and contact vertices, but none of the scalar vertices. The second contains $2$ and exactly $\mathcal C_0'$.

For any vector $x$ the row identity $(Kx)_i=\sum_{j\ne i}W(i,j)(x_i+x_j)$ is useful. In a scalar row $i$, $(Kv^*)_i$ is $k_i$ plus its old-contact row sum. Moreover $(Ku^*)_i$ is $\phi_i+k_i$ plus the old- and new-contact row sums. Hence \eqref{eq:rowparities} is precisely the pair of required equations in that row. At a degree-two auxiliary, the two scalar neighbours contribute twice to each row sum; at a degree-three auxiliary the extra neighbour $D_0$ has the same $u^*,v^*$ entries as the auxiliary itself, so both row equations vanish. At $D_0$ we have $(Ku^*)_{D_0}=\sum_{p\in\mathcal B}s_p=1$ and $(Kv^*)_{D_0}=1+\sum_{p\in\mathcal B}s_p+10=0$ in $\F_2$; the first $1$ is the edge to $5$. Since $(s,\lambda,t)=(1,0,1)$ there, the two equations follow. At $5$, $(Ku^*)_5=\sum_{p\in\mathcal B}\phi_p=0$ and $(Kv^*)_5=1$, the latter from the edge to $D_0$. Its profile is $(0,1,1,0)$, as required. At each contact the two equations follow from the prescribed column sums and the compressed certificate; no auxiliary is joined to a contact.

The three scalar conditions in \eqref{eq:selmer2}--\eqref{eq:selmer3} can also be checked without contraction. The vector $v^*$ is supported on $D_0$, zero-profile auxiliaries and zero-profile contacts, so $(s+\lambda)^Tv^*=1$. Only $D_0$ among the nonzero $s$ entries outside $\mathcal B$ contributes to $s^T(u^*+v^*)$, and its two entries cancel. The two terms $(s+t)^Tu^*$ and $t^Tv^*$ are both $1$, from $5$ and $D_0$, respectively. This verifies every local equation of Lemma~\ref{lem:local-equations}.

The positive squarefree representative of $d=5rR_0R_1$ is
\[
 d_{\rm sf}=5\left(\prod_{p\in\mathcal B}p\right)D_0\prod_{a\in\mathcal A}a\prod_{i=0}^{10} I_i\prod_{j=1}^{10}J_j.
\]
The profile sum of $\mathcal B$ is $(1,0,0,0)$, so its product is $7$ modulo $8$ and $2$ modulo $3$. The other factors give $d_{\rm sf}\equiv5\cdot7\cdot3\equiv1\pmod8$ and $d_{\rm sf}\equiv2\pmod3$, hence $17$ modulo $24$. The source classes at $2,3,5$ are
\[
\begin{aligned}
 ([r]_2,[R_0]_2,[R_1]_2)&=(14,6,1),\\
 ([r]_3,[R_0]_3,[R_1]_3)&=(1,1,1),\\
 ([r]_5,[R_0]_5,[R_1]_5)&=(3,1,1).
\end{aligned}
\]
For example, these follow from $D_0\equiv83\pmod{120}$, auxiliaries $1\pmod{120}$, and the contact profile. The covering has local points: after removing the coefficient squares, take $z=-5$ at $2$ (the three squareclasses are represented by $25,36,-28$, with $-28$ actually $14(-2)=-28$ a $2$-adic square since $-7\equiv1\pmod8$); at $3$ take $z=1-9h^2$ with $h$ a $3$-adic unit, and at $5$ take $z=-5h^2$ with $h$ a $5$-adic unit. At $3$ the three values are $-5(1-9h^2),9h^2,4-9h^2$; the first and third are square units. At $5$ the values are $25h^2,1+5h^2,3(3-5h^2)$, again squares in $\Q_5$. At infinity take $-3<z<0$. Thus the local equations at $2,3$ and the real sign condition are satisfied (the prime $5$ was also checked in the physical matrix).

Finally the Schur complements of Lemma~\ref{lem:eliminations}, first contracting the groups and then cancelling their mutual edges, give the twenty-seven-vertex matrix including its augmented column. If the physical graph has $n$ vertices, reversing the operations increases both ranks by $n-27$. Hence $\operatorname{rank}K=n-1$ and $\operatorname{rank}[K\mid\lambda]=n$. The target has $\epsilon=1$, so Lemma~\ref{lem:rankcriterion} proves the assertion.
\end{proof}

\begin{corollary}\label{cor:rational-cover}
Assume the prime-pattern realization required in Theorem~\ref{thm:uniform-selmer} and the pointwise $2$-converse/finiteness implication \cite[Theorem 1.1]{OAI2}.  Then the cover \eqref{eq:coefficient-five-cover} has infinitely many rational points.  Any fixed finite collection of rational-function guards not identically zero on the cover can be avoided.
\end{corollary}
\begin{proof}
The full $2$-Selmer dimension is three and $E_d$ has full rational two-torsion.  If its Mordell--Weil rank is $\rho_E$ and the divisible $2$-primary part of $\Sha$ has corank $t$, the Kummer exact sequence gives $\rho_E+t\le1$.  The cited pointwise implication gives finiteness of $\Sha$.  The perfect alternating Cassels--Tate pairing on finite $\Sha$ \cite{FSS} makes $\dim_{\F_2}\Sha[2]$ even, while
\[
 \rho_E+\dim_{\F_2}\Sha[2]=1.
\]
Hence $\rho_E=1$ and $\Sha[2]=0$.  Every $2$-Selmer class is rational, including the target class.  Let $P_*$ be one rational representative of the required class $\Gamma$ (the torsion translate of $\gamma$). Since $\operatorname{rank}E_d(\Q)=1$, the coset $P_*+2E_d(\Q)$ is infinite and contains a nontorsion point regardless of the torsion status of $P_*$. Away from the finitely many branch points, representatives of $\Gamma$ lift to rational points on the cover by the three squareclass identities in \eqref{eq:Gamma-gamma}.  A nonzero rational function on the smooth projective genus-one curve has only finitely many zeros and poles, so finitely many guards can be avoided.
\end{proof}

\section{Realizing the Selmer data by the twenty-one actual factors}\label{sec:realize}

We prove the prime-pattern realization for fixed data of the following kind. The positive scalar $r$ is normalized as in Section~\ref{sec:fixed}, and its exterior odd support is $\mathcal B$. The positive rational square $A>25$ is chosen so that the classes $[A-c]$, $c\in\mathcal C$, are independent modulo the span of $[-1]$ and the prime classes in $S_{\rm ht}\cup\mathcal B$. Section~\ref{sec:completeness} constructs these data, choosing the shifted Pell roots before applying Lemma~\ref{lem:three-shift}.

First choose the private primes of Lemma~\ref{lem:private}, using $S=S_{\rm ht}$ there. Then choose $D_0$ and the denominator auxiliaries from Theorem~\ref{thm:uniform-selmer}. Require them to avoid $S_{\rm ht}\cup\Supp(r)$, the supports of $A$ and all $A-c$, and the prime divisors of $1+\Omega$ and $9+\Omega$. These are finite exclusions allowed in that theorem. The local index modulus and the required polar depths at the core and denominator primes may now be prescribed (as in Section~\ref{sec:completeness}), before selecting any of the twenty-one contact primes.

Choose an integer $\Lambda>0$ clearing all rational coefficients $-D\theta_i/A_j$, with $A_0=1$ and $A_1=A$. Choose it to be a unit at all scalar-support and private primes, which is possible since $A$ and the fixed contact coefficients are units there. Put
\begin{equation}\label{eq:eta-prime-positions}
 \eta=\frac{u}{D\Lambda^2w^2},
\end{equation}
\begin{equation}\label{eq:I-J}
 I_i=u-D\Lambda^2\theta_iw^2\quad(0\le i\le10),
 \qquad
 J_j=u-D\Lambda^2\frac{\theta_j}{A}w^2\quad(1\le j\le10).
\end{equation}
Then $I_0=u$ and the exact factorization identities are
\begin{equation}\label{eq:R0factor}
 R_0=D\prod_{i=0}^{10}I_i
 \left(\frac{\Lambda w}{(u-3D\Lambda^2w^2)^6}\right)^2,
\end{equation}
\begin{equation}\label{eq:R1factor}
 R_1'=\prod_{j=1}^{10}J_j
 \left(\frac{D\Lambda^2w^2}{(Au-3D\Lambda^2w^2)^6}\right)^2.
\end{equation}
Thus the squareclasses are exactly those in \eqref{eq:rawsquareclasses}.

Here are the finite base congruences which realize all the prescribed bits. The local bounds on the tests and their index modulus are fixed as in Section~\ref{sec:completeness}, before applying Proposition~\ref{prop:position-rays}. At the fixed core and the denominator primes choose $w$ sufficiently divisible to make the required polar depths, and use the following Gaussian residues $\pi$ for each position:
\[
\begin{array}{c|c|c|c}
 \text{modulus}&\pi&\Nm(\pi)&(\Nm(1-\pi),\Nm(1+\pi))\\\hline
16&9&17\pmod{32}&(v_2=6,v_2=2)\\
3,5,11,37,2399&i&1&(2,2)\\
7&1+3i&3\pmod7&(2,6)\pmod7\\
D_0&1+i&2&(1,5)\\
a\in\mathcal A&i&1&(2,2)
\end{array}
\]
At the thirty-five private coefficient primes take the common norm character prescribed after Lemma~\ref{lem:certificate}, with any admissible Gaussian lift. At other core primes take $i$. In each case take $u$ in the corresponding norm residue class, using a sufficiently deep divisor of $w$ to make every position have that norm modulo the required prime power. The order norms at odd primes in the table are units. These data realize all fixed coefficient symbols in \eqref{eq:contact-profile}; at $D_0$, $(2/D_0)=-1$, and at each auxiliary the symbol is $+1$.

At each moving scalar-support prime $p\in\mathcal B$, Proposition~\ref{prop:unit-scale} gives $A\equiv25\pmod p$. By Lemma~\ref{lem:nine-signs} choose a unit $\eta_p$ with the prescribed twenty-one signs, compensating for the common character of $D\Lambda^2$. Then take $w=1$, $u=D\Lambda^2\eta_p$ modulo $p$. At each private prime use the matching-cluster prescriptions of Proposition~\ref{prop:crossblock}. At every other factor prime of the cross coefficients, take $w=0,u=1$, except where previous conditions already supply the known offset. At the remaining primes of the scalar or local index modulus use $w=0,u=1$. If such a prime already belongs to the scalar or private set, retain its prescribed nonzero norm residues; the norm-fibre calculation permits both order norms to be units there. All small primes have already been treated in the table.

Take the governing field to be the pure Gaussian ray field of modulus $16$ times the odd part of the combined modulus, including all required order-avoidance primes. The norm congruences modulo $32$ and all odd prime powers match the actual values in \eqref{eq:I-J}; at odd primes norm lifts exist by surjectivity on principal units. The CRT gives a single compatible residue pair (with the necessary extra powers in its modulus for the polar depths of $w$). By \eqref{eq:rayab}--\eqref{eq:normcompat}, each conditional Artin density is positive. All fields, coefficients and moduli have now been fixed. Proposition~\ref{prop:position-rays} gives arbitrarily large patterns with $\eta$ arbitrarily large. In particular the twenty-one primes can avoid every previously specified finite set and the supports of all normalizer coincidences $A\theta-3,\theta/A-3$ for $\theta\in\mathcal T_*$. None of these numbers is zero: $A>25$ is a square, and the only positive candidate in the first equation is $7197$, not a square; the second would require $A=1/7197$.

The selected primes are distinct, since $A>25$ and every positive contact ratio is less than $16$. They cannot divide $w$: otherwise $u$ would be divisible by that prime and all twenty-one prime values would coincide. In addition require that they avoid $\Supp(A)$, the nonzero contact coefficients and differences, and $\Supp(D\Lambda)$; these are finite exclusions made after fixing $A,D,\Lambda$ and before taking the prime-pattern limit. Thus every coefficient needed in the position calculation is integral, the indicated differences and the scale are units, and $w$ is a unit at the selected primes. The avoidance of the nonzero normalizer coincidences then makes both normalizers units at all twenty-one primes. The squareclass factorizations now show that each selected prime occurs in its own raw source with valuation one, and the other raw source is a unit (at $I_0$ the zero factor was omitted from $R'_1$). The exact factorizations \eqref{eq:R0factor}--\eqref{eq:R1factor} prove the squareclasses at all places, including denominator primes. Quadratic reciprocity and the fixed difference characters give the within-scale blocks $O_*$ and the same zero-contact row. The scalar rows, denominator bits and cross blocks are exactly those prescribed by Theorem~\ref{thm:uniform-selmer}; this verifies the entire physical graph, not only the independent cross entries. Corollary~\ref{cor:rational-cover} supplies the nontorsion representative required for the cover.

\section{A single square-denominator test for three sources}\label{sec:merger}

Let $a_s=r$ and let $a_0,a_1$ be nonzero rationals. In this section only, $z$ denotes the cover coordinate $z_c$, not the integer root index of $Z$. Use one structural coordinate $z$ and three square roots
\begin{equation}\label{eq:generic-cover}
 u^2=a_1z,
 \qquad v^2=a_0(z-1),
 \qquad w^2=r(z+3).
\end{equation}
Guard $uvwz(z-1)(z+3)\ne0$.  Put
\[
 c_1=0,
 \qquad c_0=1,
 \qquad c_s=-3,
 \qquad \ell_i=z-c_i,
 \qquad F=z(z-1)(z+3),
\]
\[
 e_i=F/\ell_i,
 \qquad Z_1=ue_1,
 \qquad Z_0=ve_0,
 \qquad Z_s=we_s.
\]
Take $S=S_{\rm core}$ and $\Omega=\prod_{q\in S}q$.  Define
\begin{equation}\label{eq:DzLcQc}
 D_z=z^2+\Omega,
\end{equation}
\begin{equation}\label{eq:Lc}
 L_c=\frac{Z_1^5+\Omega Z_0^5+\Omega^2Z_s^5}
 {Z_1^4+\Omega Z_0^4+\Omega^2Z_s^4},
\end{equation}
\begin{equation}\label{eq:Qc}
 Q_c=\frac{D_z^4+\Omega F^4}{D_z(D_z^3+\Omega F^3)},
\end{equation}
and
\begin{equation}\label{eq:Jmerger}
 J=ra_0a_1\left(\frac{L_c}{uvwQ_c}\right)^2,
 \qquad \gamma_i=e_i/D_z.
\end{equation}
All denominators are required nonzero, as are $J$, $U$, $W$ and $\Theta$. The numerator of $L_c$ is required nonzero through the guard on $J$. This gives a finite list of rational equations and inequations; no valuation condition is itself imposed in the certificate.

For every source test $A$ of precision $k\ge1$, set
\begin{equation}\label{eq:clip-gate}
 C_J(A)=\frac{A^2(1+J)}{1+JA^2},
 \qquad U=\frac{1-C^2J}{1+C^2J},
 \qquad T_{i,A}=U\gamma_i^{2k}G_{i,A}^{2k+1}C_J(A),
\end{equation}
where $C$ is one fixed positive integer, $U\ne0$ is guarded, and $G_{i,A}=g_G(t_i)$ for an ordinary test of group $G$ at source $i=0,1$, while $G_{s,A}=1$. Here $A$ in $C_J(A)$ denotes a tested argument, not the square scale. The contact and normalizer guards make all these group gates nonzero.  Put
\begin{equation}\label{eq:WThetaB}
 W=\prod_{i,A}\left(1+J^{1-4k}T_{i,A}^2\right),
 \qquad \Theta=\Tr_{K/\Q}(W^{-1}),
 \qquad B_\Phi=J/\Theta^2.
\end{equation}

\subsection{Local soundness outside the fixed set}

At a prime $p\notin S$, the three square equations imply that the odd-valuation pattern of $(a_s,a_0,a_1)$ is empty, a singleton, or all three.  A singleton source $i$ forces $v_p(z-c_i)>0$ odd and all other $z-c_j$ to be units; the all-three pattern forces $v_p(z)<0$ odd.  The odd support of $J$ is exactly the union of these patterns because $[J]=[ra_0a_1]$.

\begin{proposition}\label{prop:merger-sound}
For $p\notin S$, the terminal equation \eqref{eq:BB} forces every test of an odd source whose group gate is a unit to its original precision at one common place above $p$. In particular this applies to all scalar tests when the scalar source is odd. At an all-three odd pole the same successful place works for every active group.
\end{proposition}
\begin{proof}
By \eqref{eq:BB}, $B_\Phi$ cannot have a negative odd valuation at $p$. Consider a nonempty odd-source pattern at $p\notin S$, so $d=v_p(J)$ is odd. At every place above $p$ the quantity $J^{1-4k}T_{i,A}^2$ has odd valuation if nonzero, since $p$ is unramified in $K$. Hence $(1+J^{1-4k}T_{i,A}^2)^{-1}$ is integral (also if the correction is zero). Thus $\Theta$ is integral. If $d<0$, this already makes $v_p(B_\Phi)=d-2v_p(\Theta)$ negative and odd, a contradiction.

Suppose $d>0$. Call a place successful if $v(T_{i,A})\ge2k$ for every test in the product. Otherwise at least one inverse factor has depth at least
\[
 (4k-1)d-2(2k-1)=d+(4k-2)(d-1)\ge d.
\]
Every other inverse factor is integral. If every place failed, $v_p(\Theta)\ge d$, again contradicting the terminal test. Hence one common place is successful. At a singleton contact $i$, $e_i$ is a unit and $D_z$ is integral, so $v(\gamma_i)\le0$. At an all-three pole, $v_p(e_i)=v_p(D_z)=2v_p(z)$, so all three gates are units. Moreover $U$ is a unit since $C$ is integral and $d>0$. For any nonzero $A$, the two valuations in $1+JA^2$ cannot tie and $1+J$ is a unit, so
\[
 v(C_J(A))=2v(A)-\min(0,d+2v(A))=\max(2v(A),-d).
\]
For $A=0$ its valuation is $+\infty$. For a test whose group gate is a unit the successful inequality therefore gives $v(C_J(A))\ge2k$, and then $v(A)\ge k$. This holds at the same place for all such tests of every odd source.
\end{proof}

\subsection{Exact source normalization near the torsion limits}

Fix a prime $p\notin S$ and a singleton source $i$ of positive odd raw depth $n_i=v_p(a_i)$.  As the cover point approaches $z=c_i$, the term $Z_i$ uniquely dominates both numerator and denominator of $L_c$, so $L_c/Z_i\to1$ locally and $Q_c\to1$.  Since
\[
 ra_0a_1\left(\frac{Z_i}{uvw}\right)^2=a_ie_i,
\]
one gets
\begin{equation}\label{eq:Jdepth}
 v_p(J)=n_i,
\end{equation}
independently of the approach depth.  If $b_i=v_p(c_i^2+\Omega)$, when all group gates are units it is enough to prepare each required source test of precision $k$ to depth $k(n_i+b_i)$. More generally the same conclusion holds for nonnegative group-gate valuations at all other sources, provided the active source has the stated bounds for its unit-gated tests and $v(T_{i,A})\ge2kn_i$ for the remaining tests.  Indeed $e_i$ is a unit and $v_p(D_z)=b_i$ sufficiently close to $z=c_i$. The clip formula from the preceding proof gives $v(C_J(A))\ge2k(n_i+b_i)$ for each unit-gated successful source-$i$ test, so $v(T_{i,A})\ge2kn_i$. For every other source the gate has arbitrarily large positive valuation; choosing it at least $2n_i$-deep gives $v(T_{j,A})\ge4kn_i-n_i\ge2kn_i$ by the universal clip lower bound $-n_i$. For a selected contact of an ordinary source, $n_i=1$, $b_i=0$, and the other group has $v(G_{i,A})\ge1$; the lower clip bound $-1$ and the exponent $2k+1$ give $v(T_{i,A})\ge2k$ automatically for that group. At scalar-support primes all ordinary group gates are units by the contact and normalizer avoidance; at polar denominator and core primes they are units because their numerator and denominator degrees agree. This holds at the chosen place for all tests. Every inverse factor then reduces to one at that place. At any other place above $p$ its residue is zero or one by odd valuation of the correction, so the trace of the product of inverse factors is $1$ or $2$ modulo $p$ if split and is $2$ if inert. As $p>2$, $\Theta$ is a unit: in the split case its residue is $1$ or $2$, and in the nonsplit case the product is congruent to $1$ in the residue field, whose trace to $\F_p$ is $2$. These observations also apply if $c_i^2+\Omega$ has a fixed nonzero valuation; the extra depth is exactly the $b_i$ in the hypothesis.

\subsection{Uniform fixed-prime preparation}

\begin{lemma}\label{lem:coreprep}
Let $q\in S$.  Suppose all $n_i=v_q(a_i)$ satisfy
\[
 n_i\ge N_q\ge\max\{1+v_q(2),b_q+2v_q(2)\},
\]
and every source-$i$ test of precision $k$ satisfies $v(A)\ge k(n_i+1)$ at every place above $q$, with group gates of nonnegative valuation.  Then every guarded rational point of the cover satisfies
\begin{equation}\label{eq:coredepth}
 d=v_q(J)\ge\min_i n_i,
 \qquad v(T_{i,A})\ge2kd,
 \qquad v_q(B_\Phi)=d-2v_q(2)\ge b_q.
\end{equation}
\end{lemma}
\begin{proof}
Write $h_i=v_q(z-c_i)$, $H_z=\sum_i h_i$, $E_i=H_z-h_i$ and $h_z=v_q(z)$. The square equations give integral valuations of $Z_i$, with $v_q(Z_i)=(n_i+h_i)/2+E_i$. Since the weights in the fifth- and fourth-power sums have valuations $0,1,2$ and these ranges are shorter than both powers, each sum has a unique least-valued term. The minimizing index in both sums is the first of the indices at which $v_q(Z_i)$ is smallest. Thus $v_q(L_c)=\min_i v_q(Z_i)$. After dividing by $uvw$ and taking the square in $J$, the uncorrected valuation is $d_0=\min_i(n_i+E_i)$. Similarly $b=v_q(D_z)=\min(2h_z,1)$ and $v_q(Q_c)=\min(0,H_z-b)$, by the unique least terms of the corresponding weighted third- and fourth-power sums. If $h_z<0$, all $h_i=h_z$, hence $E_i=b=2h_z$ and $v_q(Q_c)=h_z$. Then $d=d_0-2h_z=\min_i n_i$. If $h_z\ge0$, all $h_i\ge0$ and $H_z\ge b$ (when $h_z>0$, $H_z\ge h_z\ge1$); thus $Q_c$ is a unit and $d=d_0\ge\min_i n_i$.

At every place above $q$, the tested arguments have positive valuation, so their clips have exactly twice their valuations. Also $U$ is a unit and $v(\gamma_i)=E_i-b$. Therefore
\[
 v(T_{i,A})\ge2k(n_i+1+E_i-b)\ge2kd,
\]
where in the integral case we use $b\le1$ and $d\le n_i+E_i$, and in the polar case we use $E_i=b$ and $d=\min n_i$. Every correction has valuation at least $d$, whence $W^{-1}-1$ has valuation at least $d$ at every place above $q$. The same is true of its conjugate, since conjugation permutes these places. Thus its rational trace satisfies $v_q(\Theta-2)\ge d$, also at the ramified prime two because the valuations are normalized to restrict to $v_q$. As $d>v_q(2)$, this implies $v_q(\Theta)=v_q(2)$, giving the result.
\end{proof}

\subsection{Real preparation and the parameter count}

For the application take
\begin{equation}\label{eq:real-signs}
 r>0,
 \qquad a_0=-R_0<0,
 \qquad a_1=-5R_1'<0.
\end{equation}
The real cover has $-3\le z\le0$. On either sign arc take $u,w>0$ with fixed sign of $v$. In the interior, $F>0$, $D_z>0$ and $Q_c>0$. As $z\to-3$, $Z_s$ dominates the two weighted sums and $L_c/Z_s\to1$, so $J\to12r$. As $z\to0$, $Z_1$ dominates and is negative, whereas the numerator of $L_c$ is positive near $-3$. Thus it vanishes at an interior point, where the corrected expression for $J$ is zero. The continuous nonnegative $J$ therefore assumes all sufficiently small positive values below $12r$. On the integer branch $r$ is a positive integer, hence $r\ge1$. Fix a positive integer $C$ with $C^{-2}<12$ and $(4C^2)^{-1}<1/112$. At $J=C^{-2}$ the computed factor $U$ tends to zero, $W\to1$, $\Theta\to2$ and $B_\Phi\to1/(4C^2)$. The clips have nonzero denominators at that point because $J>0$ and their arguments are real. On a neighbouring open subarc excluding the equality $J=C^{-2}$ and all poles and zeros of the required nonzero functions one has
\begin{equation}\label{eq:Brealarc}
 0<112B_\Phi<1.
\end{equation}

Using $u_1$ as the one structural coordinate, only $u_0,u_s$ remain as finite square roots.  The terminal ordinate $z_p$ is one further quadratic root.  Thus, before the final compiler, the additional continuous parameters are one cover coordinate and the two terminal parameters $s_p,t_p$.

\section{Simultaneous local movement on the three-source covering}\label{sec:movement}

\begin{lemma}\label{lem:movement}
Let $r>0$ and $a_0,a_1<0$, put $d=ra_0a_1>0$, and consider
\[
 E_d:y^2=x(x-d)(x+3d).
\]
Suppose $P\in E_d(\Q)$ is nontorsion and has Kummer class
\[
 \Gamma=([a_0a_1],[ra_1])
\]
in coordinates $([x+3d],[x-d])$.  Let $S_s,S_0,S_1$ be disjoint finite sets of primes $>3$, and at $p\in S_i$ suppose the source $i$ has odd valuation while the other two sources have even valuation.  Put $c_s=-3,c_0=1,c_1=0$.  Given positive integers $N_p$, a nonempty open interval $I\subset(-3,0)$ and either sign $\epsilon_0\in\{\pm1\}$, there are infinitely many rational points on
\[
 a_1z=u_1^2,
 \qquad a_0(z-1)=u_0^2,
 \qquad r(z+3)=u_s^2
\]
with
\[
\begin{gathered}
 v_p(z-c_i)>N_p\quad(p\in S_i),\qquad z\in I,\\
 u_1>0,\qquad u_s>0,\qquad \operatorname{sgn}(u_0)=\epsilon_0.
\end{gathered}
\]
Their images on $E_d$ may be chosen as $[m]P$ with $m$ positive and odd.  Finitely many nonzero rational-function guards can simultaneously be avoided.
\end{lemma}
\begin{proof}
Fix $p$ and rescale $d=p^{2k}d_0$ with $v_p(d_0)=1$. The integral equation $Y^2=X(X-d_0)(X+3d_0)$ is minimal at $p>3$, since its discriminant has valuation six; its nonsingular reduction group is additive \cite[Chapter II, Sections 2--4]{Milne}. We verify $2E_d(\Q_p)\subseteq E_0(\Q_p)$, where $E_0$ is the subgroup of nonsingular reduction. At a non-two-torsion point the duplication formula is
\[
 X(2Q)=\frac{(X(Q)^2+3d_0^2)^2}{4X(Q)(X(Q)-d_0)(X(Q)+3d_0)}.
\]
Write $h=v_p(X(Q))$. For $h\le0$ its valuation is $h$; for $h\ge2$ it is $2-h$. For $h=1$, write $X=d_0 a$ with $a$ a unit. The curve equation forces $3+v_p(a-1)+v_p(a+3)$ to be even, so one of the last valuations is positive and odd, say $j\ge1$. At either residue $a=1,-3$, $a^2+3$ is a unit for $p>3$; the doubled abscissa has valuation $1-j\le0$. Every such doubled point is nonsingular in reduction, as is $O$, proving the inclusion.

The three nonzero torsion points at $x=-3d,d,0$ have local Kummer valuation vectors $(0,1),(1,0),(1,1)$ respectively. The image has order four at an odd prime and these vectors distinguish all classes. At a singleton source the vector of $\Gamma$ equals that of $T_{c_i}$, hence $P-T_{c_i}\in2E_d(\Q_p)\subseteq E_0(\Q_p)$. Multiplication by $p$ takes this subgroup into the formal subgroup. Repeated multiplication by $p$ increases the valuation of the formal parameter by at least one, and further integral multiples preserve any attained lower depth. Translation by the torsion point, in the rescaled coordinates, satisfies
\[
 X(Q+T_c)-cd_0=\frac{\kappa_c d_0^2}{X(Q)-cd_0},\qquad
 (\kappa_{-3},\kappa_1,\kappa_0)=(12,4,-3).
\]
For $Q$ in the formal subgroup of depth $H>0$, $v_p(X(Q))=-2H$, so
\begin{equation}\label{eq:zdepth}
 v_p(z-c)=1+2H.
\end{equation}
For an odd multiple $m$, $[m]P-T_{c_i}=[m](P-T_{c_i})$. Choose an odd $L$ divisible by sufficiently high powers of the finitely many primes in the statement; every $m=L(2j+1)$, $j\ge0$, then satisfies the required local conditions and preserves the Kummer class.

The second Kummer coordinate is negative at the real place, so $P$ lies on the bounded component of $E_d(\R)$. The infinite-order point $[2L]P$ lies in the identity component, which is a circle; its positive multiples are dense there. Hence the indicated odd progression is dense in the bounded component. The arc with $z\in I$ and $\operatorname{sgn}(y)=\epsilon_0$ is a nonempty real open set on that component. At its rational points the three square roots are rational by the Kummer class; choose $u_1,u_s>0$ and $\operatorname{sgn}(u_0)=\epsilon_0$, making $y=du_1u_0u_s$. These sign choices do not affect the local conditions. The cover is smooth of genus one after completion: its function field over $\Q(z)$ is obtained by three independent quadratic extensions with branch points $0,1,-3,\infty$, of degree eight and inertia order two, and Riemann--Hurwitz gives genus one. Its map to $E_d$ is finite. A nonzero rational function has only finitely many zeros and poles on this curve; their images form a finite set to delete from the infinite progression. This completes the proof.
\end{proof}

\section{Every height contact is detected}\label{sec:detection}

At a positive odd-depth contact of $t_0$ in $\mathcal T_*$ the raw source $R_0$ has odd valuation. At a nonzero such contact of $t_1$, the raw source $R'_1$ is odd because the square scale and the twelfth-power normalizer have even valuation. At the omitted zero contact of $t_1$, write $\alpha=v_p(A)\in2\Z$ and $e=v_p(\eta)$. Then $\alpha+e>0$ is odd, so $e$ is odd and in particular nonzero. If $e>0$, $\eta$ is at the zero contact of the first slope and the other ten factors and the normalizer are units; $v_p(R_0)=e$. If $e<0$, all eleven numerator factors have valuation $e$ and the twelfth-power denominator has valuation $12e$, hence $v_p(R_0)=-e$. In both cases $R_0$ has odd valuation, the gate $g_L(t_0)$ is a unit (at the zero contact or at the pole, respectively), and the normalized tests at $t_1$ have unit normalizer. The first source contains those tests as well, so the recovery of the Pell or first-group comparison uses this source, not an absent zero factor of $R'_1$. At every genuine contact of the first slope, or nonzero contact of the second slope, the gate for its own group is a unit, by the coefficient exclusions; the other group's gate has positive valuation. The appropriate normalized list at the actual slope has unit normalizer. All statements concern primes outside the fixed height-exception set.

Thus Proposition~\ref{prop:merger-sound} and Lemma~\ref{lem:local-comparison23} imply separately
\begin{equation}\label{eq:contact-divisibility}
 \begin{aligned}
 M_{\mathcal T,S_{\rm ht}}(t_j)^{k_L}&\mid\Delta &&(\Delta\ne0),\\
 M_{\mathcal T_N,S_{\rm ht}}(t_j)^{k_N}&\mid|\num(\beta-n)| &&(\beta\ne n),
 \end{aligned}\qquad j=0,1.
\end{equation}
No primality assumption is made in the soundness direction. The auxiliary eleventh root need not occur in either height radical.

\section{Soundness: the two height contradictions}\label{sec:soundness}

\begin{lemma}[Pell index at a discriminant prime]\label{lem:lucas-growth}
Let $a_0\ge2$ be an integer, $d_0=a_0^2-1$, and let $u,z\in\Z$ satisfy $u^2-d_0z^2=1$ with $z\ne0$. There is an integer $j\ge1$ such that $|z|$ is the coefficient of $\sqrt{d_0}$ in $(a_0+\sqrt{d_0})^j$. In particular,
\begin{equation}\label{eq:lucasgrowthself}
 \log|z|\ge(j-1)\log2.
\end{equation}
For every prime $p\ge5$ dividing $d_0$ one has
\begin{equation}\label{eq:pell-LTE}
 v_p(z)=v_p(j).
\end{equation}
\end{lemma}
\begin{proof}
Here $d_0$ is nonsquare. Write $\varepsilon=a_0+\sqrt{d_0}$. Multiplying the norm-one unit $u+z\sqrt{d_0}$ by $-1$ and taking its inverse if necessary gives a unit $v>1$ in $\Z[\sqrt{d_0}]$ of norm one. The element $\varepsilon$ is the least such unit: for any $w=A+B\sqrt{d_0}>1$ of norm one, $B=(w-w^{-1})/(2\sqrt{d_0})$ is a positive integer, hence $A=\sqrt{1+d_0B^2}\ge a_0$ and $w\ge\varepsilon$. Multiplying $v$ by a suitable integral power of $\varepsilon$ to put it in $[1,\varepsilon)$ therefore gives $1$. Thus $v=\varepsilon^j$ for $j\ge1$, and sign and inversion do not affect $|z|$. The coefficients $q_j$ of $\sqrt{d_0}$ in $\varepsilon^j$ satisfy $q_0=0$, $q_1=1$, $q_{j+1}=2a_0q_j-q_{j-1}$. Induction gives $q_j\ge(2a_0-1)^{j-1}\ge2^{j-1}$, proving \eqref{eq:lucasgrowthself}.

For $p\ge5$ dividing $d_0$ the integer $a_0$ is a $p$-unit. Expanding the binomial gives
\[
 q_j=ja_0^{j-1}+
 \sum_{1\le m\le (j-1)/2}\binom{j}{2m+1}a_0^{j-2m-1}d_0^m.
\]
By $(2m+1)\binom{j}{2m+1}=j\binom{j-1}{2m}$, each summand in the sum has valuation at least $v_p(j)+m-v_p(2m+1)$. For $p\ge5$ and $m\ge1$, $p^m>2m+1$, so this lower bound is at least $v_p(j)+1$. The initial term has valuation exactly $v_p(j)$, and \eqref{eq:pell-LTE} follows.
\end{proof}

Write $B=B_{\rm ind}\ge1$. At every odd scalar contact of $\beta$ outside $S_{\rm ht}$ the valuation of $r$ is odd by \eqref{eq:rdef}. Proposition~\ref{prop:merger-sound} supplies the ten scalar tests at a common place; because these tests are rational, the ten inequalities hold in $\Q_p$. Lemma~\ref{lem:local-comparison23} and the five-contact height bound give \eqref{eq:scalarheight}. For either ordinary discrepancy, \eqref{eq:contact-divisibility} and the two five-contact height estimates give
\[
 h(t_i)\ll |\Delta|^{24/k_L}\ (\Delta\ne0),\qquad
 h(t_i)\ll J_\beta^{24/k_N}\ (\beta\ne n),
 \quad i=0,1,
\]
where $J_\beta=|\num(\beta-n)|$. Also $h(A)\le h(t_0)+h(t_1)$ and \eqref{eq:shiftheight} gives $4h(R)\le h(A)+14h(\rho)+O(1)$. Since $h(\rho)\le5h(\beta)+O(1)$, \eqref{eq:traceheight} yields constants independent of $M$ and $X$ with
\begin{align}
 B^2&\ll 1+|\Delta|^{1/22}+\sqrt{|z|} &&(\Delta\ne0),\label{eq:sound1}\\
 B^2&\ll 1+J_\beta^{3/2}+\sqrt{|z|} &&(\beta\ne n).\label{eq:sound2}
\end{align}
All constants depend only on the fixed carrier, tests, contact configurations, multiplier lists and fixed exceptional sets. In particular $M$ has not entered any of the local or height constants; the trace estimate holds for arbitrary triples of nonzero multiples of the fixed point $P$.

Since $\Delta$ is a fixed integer polynomial of degree at most $22$, we have $|\Delta|\ll B^{22}$. Hence \eqref{eq:sound1} bounds $B$ by a fixed constant whenever $\Delta\ne0$. Taking $M$ larger than this constant contradicts $B\ge |z|\ge M$. Thus
\begin{equation}\label{eq:Delta0}
 \Delta=0.
\end{equation}

We can now improve the scalar height estimate. Put $u=t-nz+1$. By \eqref{eq:Delta0} and the guards on $n,z$,
\[
 u^2-\mathfrak D(n)z^2=1,\qquad
 \mathfrak D(n)=a_{\rm P}(n)^2-1>0.
\]
Apply Lemma~\ref{lem:lucas-growth} with $a_0=a_{\rm P}(n)$ and let $j$ be the resulting positive Pell index. Let $p$ be any odd contact prime of $\beta$ outside $S_{\rm ht}$. At such a prime $\beta$ is integral. By the scalar tests, $p^{48}\mid z$, $t/z$ is $p$-integral and $t/z\equiv\beta\pmod p$. Hence $u\equiv1\pmod p$ and $u+1$ is a unit. The exact Pell equation gives
\[
 \frac{u-1}{z}=\frac{\mathfrak D(n)z}{u+1}\in p\Z_p.
\]
As $t/z=n+(u-1)/z$, we conclude that $n\equiv\beta\pmod p$. The contact condition says $p\mid r_*(\beta)$ in $\Z_p$; consequently $p\mid r_*(n)$ and $p\mid\mathfrak D(n)$. Since $p\ge5$, \eqref{eq:pell-LTE} now gives $p^{48}\mid j$. This holds for every such contact, so
\begin{equation}\label{eq:improved-scalarheight}
 M_{\mathscr C,S_{\rm ht}}(\beta)^{48}\mid j,
 \qquad h(\beta)\ll \sqrt j.
\end{equation}
The second assertion uses the exponent $24$ of the same five-contact height estimate. This is the only stage at which the exact Pell equation is used for the scalar height bound.

If $\beta\ne n$, increase $M$ if necessary so that the $\sqrt{|z|}$ term in \eqref{eq:sound2} is at most half of $B^2$ for all $B\ge M$. Since $J_\beta\ge1$, it follows that $B^2\ll J_\beta^{3/2}$. The elementary numerator estimate $J_\beta\le(1+B)\exp(h(\beta))$ gives
\[
 \log B\ll1+h(\beta)\ll1+\sqrt j.
\]
But \eqref{eq:lucasgrowthself} implies $\log B\ge(j-1)\log2$. Thus $j$ is bounded, and the preceding upper bound then bounds $B$ by another fixed constant, independent of $M,X$. A final increase of $M$ excludes this possibility as well. We obtain
\begin{equation}\label{eq:beta-n}
 \beta=n\in\Z.
\end{equation}
Writing $X=a/b$ in lowest terms, integrality of $2X^2+3$ gives $b^2\mid2$, so $b=1$ (for $b>0$). Every accepted certificate has $X\in\Z$.

\section{Completeness and preparation of the single pole input}\label{sec:completeness}

Fix $X\in\Z$. Normalize $r>0$ as in Section~\ref{sec:fixed}. For $q\in S_{\rm core}\cup\mathcal B$ write $n_s(q)=v_q(r)$ and put $b_s(q)=1$ in the core, and $b_s(q)=v_q(9+\Omega)$ outside it. For a scalar test of tag $k$ require depth $k(n_s(q)+b_s(q))$, as required by Lemma~\ref{lem:coreprep} and the singleton normalization. These targets are fixed before choosing the root points. In particular the tag-$48$ depth is $48(n_s(q)+b_s(q))$.

First choose $n=\beta=2X^2+3$ and $N=[n]P$. The guards on $n$ hold, so $a_{\rm P}(n)\ge2$ and $d_0=\mathfrak D(n)>0$ is nonsquare. We prepare the shifted Pell solutions using the norm-one unit
\[
 \varepsilon=a_{\rm P}(n)+\sqrt{d_0}.
\]
For any positive integer $K_0$, its multiplication matrix in the basis $1,\sqrt{d_0}$ has determinant one and finite order modulo $K_0$. Thus there are arbitrarily large positive indices $j$ with
\begin{equation}\label{eq:pell-complete}
 u+z\sqrt{d_0}=\varepsilon^j,\qquad u\equiv1\pmod{K_0},\qquad z\equiv0\pmod{K_0}.
\end{equation}
Set $t=nz+u-1$; then $t,z>0$, $\Delta=0$, and $t$ is also divisible by $K_0$. We specify the fixed modulus $K_0$ next.

For each $q\in S_{\rm core}\cup\mathcal B$, choose a positive integer whose multiple of $P$ enters the isometric formal-logarithm subgroup at every place above $q$. A common multiple $K_{\rm sc}$ of these integers may be taken divisible by $64$ and every such $q$. Choose $a_q\ge v_q(K_{\rm sc})$ sufficiently large that
\begin{equation}\label{eq:anchor-progression}
 h_0\equiv0\pmod{K_{\rm sc}},\qquad
 h_0\equiv q^{a_q}\pmod{q^{a_q+1}}
 \quad(q\in S_{\rm core}\cup\mathcal B)
\end{equation}
puts both rational components of $\rho_E([h_0]P)$ at the prescribed depth. These congruences are compatible; take $a_2\ge6$. In the isometric formal neighborhood, for integers $m$ divisible by $K_{\rm sc}$ and $m\ne0$, one has
\[
 v_{\mathfrak q}(z_E([m]P))=v_q(m)+\gamma_{q,\mathfrak q}
\]
with fixed constants $\gamma_{q,\mathfrak q}$ (apply the formal logarithm to a fixed nonzero multiple in that subgroup). The function $\rho_E$ has a double zero at $O$.

Take $K_0$ divisible by $M,K_{\rm sc},4$ and sufficiently high powers of the finitely many prepared primes. For $u,z,t$ as in \eqref{eq:pell-complete} the identity
\[
 \frac{t}{z}-n=\frac{u-1}{z}=\frac{d_0z}{u+1}
\]
holds. The valuation of $u+1$ is zero at odd prepared primes, and is one at $2$, since $u\equiv1\pmod4$. Hence $t/z$ is integral at every prepared prime and approaches $n$ to arbitrarily prescribed precision as $v_q(K_0)$ increases. The two points $Z=[z]P$, $T=[t]P$ are in the required deep formal groups. Their raw parameter ratio $z_E(T)/z_E(Z)$ approaches $t/z$ uniformly to arbitrary depth: in the deep formal group the logarithm is $Z+O(Z^2)$ as a convergent power series in a local parameter $Z$, so its quotient differs from the raw parameter quotient by an arbitrarily small error when both parameters are sufficiently small and their quotient is integral. This applies also at bad and ramified primes after entering a sufficiently deep formal-logarithm subgroup. Increasing $K_0$ thus ensures the depth for the last pair of scalar tests. It ensures the depth of $\rho_E(T)$ and $\rho_E(Z)$ as well. Finally $v_{\mathfrak q}(z_E(Z)/z_E(H))=v_q(z)-a_q$, uniformly for $h_0$ in \eqref{eq:anchor-progression}. Choose $v_q(K_0)\ge a_q+48(n_s(q)+b_s(q))$. To pass from these bounds at all places to bounds for the rational components, use the integral basis $1,\sqrt2$ of $K$; at the ramified prime $2$ require the relevant difference to belong to $q^d(\mathcal O_K\otimes\Z_q)$ for the target depth $d$, increasing the depths if needed. All ten scalar tests now have their required depths, uniformly in the anchor progression. These choices of $K_0$ and $a_q$ precede the choice of the index $j$.

As $j$ runs through multiples of the fixed order used in \eqref{eq:pell-complete}, $z$ tends to infinity. Set $Q=[z/M]P$, so $Z=[M]Q$, and set $T=[t]P$. The trace values in \eqref{eq:Rtrace} have unbounded height by \eqref{eq:traceheight}. The scalar support and the constant squareclass space of Section~\ref{sec:realize} are fixed; choose one of these triples of indices and one shift so that the cross classes are independent by Lemma~\ref{lem:three-shift}. This choice fixes $n,t,z$ before any of the contact primes is selected.

Choose the private primes, $D$ and the physical Selmer data in the order of Section~\ref{sec:realize}; all denominator primes avoid the supports specified there, including those of $1+\Omega$ and $9+\Omega$. Choose $\Lambda$ clearing the coefficients. Before selecting $\eta$, choose an integer $h_*$ in the scalar progression avoiding the anchor poles and the two logarithm-denominator zeros. These exceptional values are finite, because the functions are nonzero rational functions on the carrier (the formal parameter has a simple zero at $O$, and the logarithm truncation starts with the linear term), and $P$ is nontorsion. Temporarily set $H=[h_*]P$ and $U_i=[n_i]H$ for $i=1,2,3$, with $(n_1,n_2,n_3)=(n,t,z)$. At the core and denominator places, continuity gives a finite lower bound for every unnormalized ordinary test on a neighborhood of this reference anchor, with $U_i=[n_i]H$. A common index modulus $N_{\rm loc}$ ensures these bounds whenever $h_0\equiv h_*\pmod{N_{\rm loc}}$: a sufficiently divisible multiple of $P$ enters any prescribed open formal subgroup. Take $N_{\rm loc}$ divisible by $64$ and the entire modulus of \eqref{eq:anchor-progression}. All odd prime divisors of $N_{\rm loc}$ enter the order-avoidance list before selecting the contacts. In this construction the two ordinary groups have the same first role, so there is no conflicting assignment of a local point.

Choose the polar depths in the base system of Section~\ref{sec:realize} as follows. At a core or denominator prime put $\nu=-v_q(\eta)$, $\alpha=v_q(A)$ and $\alpha_0=0,\alpha_1=\alpha$. For $\nu$ sufficiently large, comparison with the fixed contact coefficients gives the exact values
\begin{gather*}
 v_q(R_0)=\nu,\  v_q(5R_1')=2\nu-12\alpha+v_q(5),\\
 v_{\mathfrak q}(\widetilde D_{j,i})=v_{\mathfrak q}(D_i)+(2k_i+1)(\nu-\alpha_j).
\end{gather*}
For each $j$ the last expression exceeds $k_i(v_q(R_0)+1)$ and $k_i(v_q(5R_1')+1)$ when $\nu$ is large, because its coefficient of $\nu$ is $2k_i+1$. Both group gates are units for these polar slopes at sufficiently large depth. At core primes the already prepared scalar depth and these ordinary bounds give exactly the conditions of Lemma~\ref{lem:coreprep}. At denominator primes outside the core only $R_0$ has odd valuation; its required singleton depth is $k_i\nu$ because $1+\Omega$ is a unit there. The bounds on the unnormalized tests were fixed in advance, so one can impose the necessary large divisor of the prime-pattern parameter $w$ at these primes before taking the counting limit.

Section~\ref{sec:realize} now gives $\eta=u/(D\Lambda^2w^2)>3$ and the twenty-one prime factors with the prescribed rays and order avoidance. Both ordinary normalizers are units at each selected prime. The selected primes exceed all the fixed exceptions and avoid $\Supp(r)$, the support of $D\Lambda$, the scale and normalizer coincidences, and the prime divisors of $1+\Omega$ and $9+\Omega$. They have $p\equiv17\pmod{32}$ and $(7/p)=-1$. The complex-multiplication order formula in \cite[Section 7]{Sun38} identifies the two reduction-group cardinalities with $d^+(p)=\Nm(1+\pi)$ and $d^-(p)=\Nm(1-\pi)$ (up to the corresponding choice of prime above $p$). The simultaneous avoidance of their odd common divisors is supplied by the position-dependent form of that theorem, namely \cite[Proposition 10.2]{Sun38}. Put
\[
 L_+=\lcm_p d^+(p)\ \ \t{and}\ \ L_-=\lcm_p d^-(p)
\]
over the twenty-one primes. They satisfy $\gcd(L_+,L_-)=4$, $v_2(L_+)=2$, $v_2(L_-)=6$, and their odd parts avoid the already fixed index modulus. The generalized CRT gives infinitely many indices $h_0\equiv h_*\pmod{N_{\rm loc}}$ with
\[
 h_0\equiv0\pmod{L_+}\ \ \t{and}\ \  h_0\equiv64\pmod{L_-}.
\]
At odd primes this uses order avoidance and the gcd condition; at two all residues agree with zero modulo $64$. Avoid the finitely many anchor guards and set
\[
 H=[h_0]P\ \ \t{and}\ \ U_i=[n_i]H\quad(i=1,2,3).
\]
These points are in the cyclic subgroup; no variable for the integer $n_i$ or for the indicated multiplication is required in the final polynomial. The displayed choice is used only to prove existence of the freely quantified local points. At the chosen place of each contact, $H$ and $V_0^\sigma$ are formal points, and so are $U_i$ and $V_i^\sigma$, since $V_i=[n_i]V_0$. Their truncated logarithm quotients agree with the respective integer $n_i$ to precision $k_L$. Since $\Delta=0$ and $n=\beta$, all ordinary raw tests meet their tags there, for both groups. Both normalizers are units, so the normalized tests meet those tags as well. At the core and denominator primes the reference neighborhood and polar depths give the previously prescribed bounds. At scalar-support primes the ordinary slopes avoid the contacts and both normalizers by Section~\ref{sec:realize}; the ordinary group gates have nonnegative valuation, so the inactive ordinary tests are suppressed by the cover movement, independently of their raw values. This completes the simultaneous local preparation.

The exact squareclass factorizations show that outside the core every odd source is a singleton: either a prime of $\mathcal B$, a denominator auxiliary (including $D_0$), or one of the twenty-one contacts. At scalar primes the required depths were arranged in the scalar progression. At the selected ordinary primes the odd source depth is one; at the denominator primes it is $\nu$. In all these cases the normalization in Section~\ref{sec:merger} supplies the required estimates, including $v_p(9+\Omega)$ at scalar primes. Now the Selmer calculation and Corollary~\ref{cor:rational-cover} give a nontorsion representative in the desired class. Apply Lemma~\ref{lem:movement} to move it towards the corresponding torsion limit at every odd prime outside the core and into the real open arc of Section~\ref{sec:merger}. The arc is chosen after fixing $H,U_i$ and all tests. All necessary guards are nonzero functions there (in particular $J>0$, $U\ne0$ and every correction factor is positive), so the same progression can avoid all exceptional points. At each odd source prime the trace is a unit, and $v_p(B_\Phi)$ equals the positive odd source depth. At other primes outside the core $v_p(B_\Phi)$ is even, because $[B_\Phi]=[ra_0a_1]$. At core primes Lemma~\ref{lem:coreprep} gives $v_q(B_\Phi)\ge1$.

On the chosen real arc $0<B_\Phi<1/112$. It follows that $b=112B_\Phi\in(0,1)$ has a square denominator; multiplying by $112$ preserves nonnegative depths at $2,7$ and gives $v_2(b)\ge5$. The positive squarefree representative of $[B_\Phi]$ is $d_{\rm sf}\equiv17\pmod{24}$, as proved in Theorem~\ref{thm:uniform-selmer}. Multiplication by $112$ changes its squareclass by $7$; removing an odd square factor does not affect the residue modulo $8$, so the squarefree representative of $b$ is $7$ modulo $8$. All conditions of \cite[Lemma 2.2]{BB} are now verified. It supplies $s_p,t_p,z_p$ in \eqref{eq:BB}. This proves completeness.

\section{Compilation and verification}\label{sec:compile}

We give the finite choice rules to account for the number of unknowns. Write an affine preimage under $[m]$ as $x=u+v\sqrt2$, $y=y_0+y_1\sqrt2$. The free coordinates are $u,v\in\Q$. Equating rational components gives
\[
 y_0^2+2y_1^2=F_0\ \ \t{and}\ \ 2y_0y_1=F_1,
\]
where
\[
 F_0=u^3+6uv^2-11u+12v\ \ \t{and}\ \ F_1=3u^2v+2v^3-11v+6u.
\]
If $F_1\ne0$, adjoin a root $a_0$ of $a_0^4-F_0a_0^2+F_1^2/2=0$ and compute $(y_0,y_1)=(a_0,F_1/(2a_0))$. The polynomial is separable, since a repeated root would force $F_0^2=2F_1^2$, impossible with nonzero rational $F_1$. If $F_1=0,F_0\ne0$, take the two finite alternatives $(a_0,0)$ with $a_0^2=F_0$ or $(0,a_0)$ with $a_0^2=F_0/2$. If $F_0=F_1=0$ take $(0,0)$. These charts exhaust the rational solutions and have rank at most four. Every point of $[m]E(K)$ has an affine preimage under $[m]$, including $O$ (use $(0,0)$, since $m$ is even). Computing the fixed multiplication $[m]$ does not introduce free coordinates.

For adding affine points $V,W$ with different abscissas use the slope $\lambda=(y(W)-y(V))/(x(W)-x(V))$; for $V=W$ with nonzero ordinate use $\lambda=(3x(V)^2-a^2)/(2y(V))$. The sum has abscissa $\lambda^2-x(V)-x(W)$ and ordinate $\lambda(x(V)-x(V+W))-y(V)$. Include the identity cases and the equal-abscissa opposite-ordinate case giving $O$, including zero-ordinate doubling. These rational charts, iterated for the fixed multiplications, give the group law without any further free coordinates. They also cover every specialization in the parameter evaluations. The guards in Section~\ref{sec:carrier} and the rational expressions used later are imposed on the resulting points, not on arbitrary preimages.

For the cover, choose $u_1$ freely and compute $z_c=u_1^2/(-5R_1')$. The other two roots are given by monic quadratic equations, with nonzero right-hand sides by the cover guards. The terminal root $z_p$ is another monic quadratic root, with a linear zero-root branch when its right-hand side vanishes. The finite multiplier and shift branches and all charts are fixed finite alternatives. Thus for each specialization of the free coordinates the remaining choices lie in a finite algebra of rank at most
\begin{equation}\label{eq:finiterank}
 4^7\cdot2^2\cdot2=2^{17}.
\end{equation}
It suffices that this rank is uniformly bounded; no claim on the degree of the final polynomial is made.

For clarity, the retained compiler of \cite[Section 19]{Sun38} is applicable to this tower even though the terminal coefficient depends on the preceding roots. We recall the argument. On each specialization take the finite reduced algebra of the allowed geometric choices, splitting into actual-degree and zero-root cases and localizing at every required nonzero denominator; in a finite reduced algebra this discards precisely the factors on which the denominator vanishes. At each stage the remaining equations are monic separable on the corresponding factors. Separating linear combinations of the finite coordinates can be chosen from a fixed finite integer grid: for each pair of distinct geometric points, failure to separate is one proper linear hyperplane, so a grid with more entries on each axis than the number of pairs contains a successful choice. Its monic characteristic polynomial $P(T)$ is separable and its powers generate the finite algebra. Express the finite coordinates in this algebra and retain the factor of $P$ selected by all equalities and inequations: take the monic gcd with the numerator polynomials for equalities, then remove the gcd with the product of numerator polynomials for inequations. All denominators are treated as nonzero guards first. This retains exactly the allowed geometric tuples. A rational root of the retained polynomial yields a unique Galois-invariant tuple, hence a rational tuple, and conversely.

All these procedures are uniform after finitely many branches recording leading coefficients, actual degrees, gcd pivots, nonzero separation discriminants and finite-algebra matrix pivots, using their fixed degree bounds. More explicitly, in a finite reduced algebra localization at $g$ is the multiplication image $gA$, and the factor on which a radicand vanishes is the kernel of its multiplication map. Bases, induced units and multiplication tables for these factors are obtained by Gaussian elimination with rank and nonzero-minor branches. Thus the successive dependent quadratic extensions do not require an additional rational parameter for a denominator or an idempotent. Empty branches are discarded. On each surviving branch the retained monic polynomial is $T^d+\sum_{j=1}^d(N_j/D)T^{d-j}$, with polynomial coefficients $N_j,D$ in the free rational coordinates (including $X$). Split into shifts $T\mapsto T$ or $T\mapsto T-1$ so that a nonzero root is available on at least one branch whenever a root exists. If $G$ is the product of all remaining polynomial nonzero guards, including $D$, the one-variable reciprocal equation
\[
 1+\sum_{j=1}^d N_j D^{2j-1}G^j W_0^j=0
\]
is impossible when $DG=0$. Otherwise its roots correspond precisely to nonzero roots of the monic polynomial by $T=(D^2GW_0)^{-1}$. The left-hand side is also $1$ when $W_0=0$. Thus all guards are enforced without an extra inverse variable. A sum of squares combines the remaining rational equalities in each branch, and a product combines the finite disjunction; the same $W_0$ is reused. Clearing constant coefficient denominators gives an integer-coefficient polynomial with the required projection.

The free quantities other than $X$ are the fourteen abscissa components, the slope $\eta$, the cover coordinate $u_1$, the two terminal parameters $s_p,t_p$, and this one compiler variable. The auxiliary primes, integer indices, local valuation depths, and prime-pattern numerator and denominator occur only in the completeness proof and are not quantified separately. Consequently the number of auxiliary variables is
\begin{equation}\label{eq:finalcount}
 14+1+1+2+1=19.
\end{equation}
Sections~\ref{sec:soundness} and \ref{sec:completeness} prove the two implications of Theorem~\ref{thm:main}. This completes its proof relative to the arithmetic inputs specified there. The shifted Pell construction changes neither the square-denominator criterion nor the pointwise implication. Its additional prime patterns use only the fixed-length formulation of Proposition~\ref{prop:position-rays} with $k=21$.

\Ack. This work is assisted by AI. The authors are responsible for the mathematical contents.

\end{document}